\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother
\newcommand{\papercontents}{{\setcounter{tocdepth}{2}\hypersetup{linkcolor=black}\tableofcontents}}
\title[Noninvertible components of plane Keller maps]{Dimension Bounds for Noninvertible Components of Varieties of Plane Keller Maps}
\author{Ryosuke Adachi}
\date{December 22, 2026}
\begin{document}
\begin{abstract}
The plane Keller maps of degree at most $d\ge2$ with Jacobian determinant one
form an affine variety, in which the automorphisms form a closed subset of
dimension $d+5$. We call an irreducible component not contained in this subset
noninvertible; its general member would be a counterexample to the plane
Jacobian conjecture. We prove that every noninvertible component has dimension at least
$11$ and at most $\lfloor d/4\rfloor+7$. The previously
known bounds were $3$, due to Jelonek, and $\lfloor2d/3\rfloor+5$. For the upper bound, we use an edge of the
Newton polygon to exclude degrees of the Hamiltonian potentials of tangent
vectors. For the lower bound, we show that
a plane Keller map that relates a nonzero affine vector field on the source to
a polynomial vector field on the target is an automorphism.
\end{abstract}
\maketitle
\papercontents
\section{Introduction}\label{sec:intro}
A \emph{Keller map} is a polynomial self-map of complex affine space whose
Jacobian determinant is a nonzero constant. The Jacobian conjecture asserts
that every Keller map is an automorphism. Alp\"oge's noninjective Keller map
of $\mathbb C^3$ has been verified formally \cite{AFP}, and Gao gives
counterexamples in every dimension greater than two \cite{Gao}. The plane
Jacobian conjecture remains open.

Let $J_d$ be the affine variety of polynomial maps $F=(F_1,F_2)$ of
$\mathbb C^2$ with $\det DF=1$ and $\deg F=\max(\deg F_1,\deg F_2)\le d$, and
let $G_d\subset J_d$ be the subset of automorphisms. Bass, Connell and
Wright proved that $G_d$ is closed in $J_d$ \cite[I, Corollary~(1.6)]{BCW}.
For $d\ge2$, we have $\dim J_d=\dim G_d=d+5$, and every irreducible
component of $J_d$ of dimension $d+5$ consists of automorphisms
\cite[Theorem~1.1]{Dim}.

An irreducible component $C$ of $J_d$ is \emph{noninvertible} if it is not
contained in $G_d$, and a Keller map is \emph{noninvertible} if it is not an
automorphism. Since $G_d$ is closed, the general member of such a
component is a counterexample to the plane Jacobian conjecture, as observed by
Jelonek \cite[Theorem~2.2]{Jelonek} and Xavier \cite[Theorem~1.1]{Xavier}.
We ask how large a noninvertible component can be.

\subsection{Results}\label{subsec:results}
We bound the dimension of a noninvertible component from both sides.

\begin{theorem}\label{thm:bounds}
For every integer $d\ge2$, every irreducible component $C$ of $J_d$ that is not contained in $G_d$ satisfies
\[
 11\le\dim C\le\lfloor d/4\rfloor+7 .
\]
\end{theorem}

For $d\le15$, the two bounds are incompatible, so $J_d=G_d$. This is far weaker
than Moh's theorem that the plane Jacobian conjecture holds for maps of degree
at most $100$, quoted in \cite[\S6]{Furter}. The interest of \cref{thm:bounds}
lies in the restriction it places on the families in which a counterexample
would have to occur. The upper bound is linear in $d$, and a bound of order $o(d)$
would prove the plane Jacobian conjecture (\cref{prop:linear}).

For the upper bound, we follow \cite{Dim}. Let $J_d^0\subset J_d$ be the
subset of maps with $F(0)=0$ and $DF(0)=I_2$, and put $G_d^0=G_d\cap J_d^0$
\cite[Section~2.1]{Dim}. We bound the dimension of a family of maps in $J_d^0$
by the number of possible degrees of the Hamiltonian potentials of its tangent
vectors. These are the polynomials $H$ whose brackets with the coordinate
functions give the tangent vector, called potentials in \cite{Dim}. Suppose that a leading form of the maps, the homogeneous part of top
degree of a coordinate function of maximal degree, has two distinct linear
factors whose multiplicities have greatest common divisor $g$. Then these
degrees are $hk$ with $h=d/g\ge3$ and $1\le k\le2g$ \cite{Dim}. The terms on
the first edge of the Newton polygon of a coordinate function form a power
$E^{g/L}$ with $L\ge2$ (\cref{lem:normal-form,lem:index}). Above a threshold,
only the multiples of $L$ occur as $k$ (\cref{prop:stratum}).
\Cref{sec:reductions} treats the cases where this is not enough.

The lower bound rests on the following theorem.

\begin{theorem}\label{thm:symmetry}
Let $F$ be a Keller map of $\mathbb C^2$, let $V$ be a nonzero affine vector field on the source and $W$ a
polynomial vector field on the target with $DF\cdot V=W\circ F$. Then $F$ is an automorphism.
\end{theorem}

We split $V$ into its semisimple and nilpotent parts. The nilpotent case uses
Rentschler's theorem on locally nilpotent derivations \cite{Rentschler},
\cite[Corollary~1.2.6]{Miyanishi}, and the semisimple case reduces to a
theorem of Shaska \cite[Theorem~3.4]{Shaska}.
A nonzero tangent vector to the stabilizer of a map in $J_d^0\setminus G_d^0$
under affine changes of coordinates on the source gives such a $V$. So the
stabilizers are finite, and every irreducible component of
$J_d^0\setminus G_d^0$ has at least the dimension $6$ of the group
$\mathrm{Aff}_2$ of invertible affine maps of $\mathbb C^2$. Restoring the
value and the derivative at the origin adds five dimensions
\cite[(2.1)]{Dim}.

\subsection{Relation to earlier work}\label{subsec:earlier}
\emph{Dimension of $J_d$ and $G_d$.} This paper continues \cite{Dim}, which
shows that the noninvertible components have dimension at most $\lfloor2d/3\rfloor+5$ \cite[Theorem~1.1]{Dim}. The first
edge of the Newton polygon lowers this bound to $\lfloor d/4\rfloor+7$, which is
smaller for $d\ge6$. The relation of $\dim G_d$ to the dimensions computed by
Furter \cite{Furter} and reported by Peretz \cite{Peretz} is explained in
\cite[Section~1.3]{Dim}.

\emph{Lower bounds for components.} The known lower bounds come from composing
a map with automorphisms, and we add the affine maps of the source. Jelonek composes on the source with
$\mathrm{SL}_n(\mathbb C)$ and proves that every irreducible component of the
variety of maps of $\mathbb C^n$ of degree at most $d$ with Jacobian determinant
one has dimension at least $n^2-1$ \cite[Theorem~2.2]{Jelonek}. In the plane,
this is $3$. The isomorphism \cite[(2.1)]{Dim},
which composes on the target, gives $5$ at once. Using the affine maps of the
source requires their stabilizers to be finite. \Cref{thm:symmetry}
gives this for noninvertible maps, so the bound $11$ concerns only
noninvertible components.

\emph{Equivariant Keller maps.} \Cref{thm:symmetry} is an infinitesimal form
of the equivariant Jacobian conjecture in the plane, in which the source and
the target may carry different actions. For the multiplicative group, Shaska
proves that a Keller map of the plane that intertwines algebraic actions on the
source and the target, nontrivial on the source, is an automorphism
\cite[Theorem~3.4]{Shaska}. Dubouloz and Palka prove the equivariant Jacobian
conjecture for an effective action of an infinite algebraic group on
$\mathbb Q$-homology planes of negative Kodaira dimension, except for certain
pseudo-planes, which are not isomorphic to $\mathbb C^2$
\cite[Theorem~A]{DuboulozPalka}. Their theorem uses
one action on both the source and the target. We do not know an earlier proof of
the case of \cref{thm:symmetry} in which the nilpotent part of $V$ is nonzero,
where the additive group may act differently on the target. In
\cref{thm:symmetry}, $W$ need not generate an action of an algebraic group.

\emph{Newton polygons of Jacobian pairs.} Most of the structure of the first
edge that we use is known. A Jacobian pair is a Keller map written as a pair
of polynomials. Makar-Limanov derived a differential equation for the terms of
a Jacobian pair on an edge of its Newton polygon \cite{MakarLimanov}.
Makar-Limanov and Trakhtenberg showed that the terms on the first edge form a
proper power, proved the relations of \cref{lem:edge-arithmetic} and the
inequality $L\ge2$, and bounded the slope of the first edge
\cite[pp.~8--11]{MLT}. Valqui, Guccione and Guccione proved the proper power,
the relations and a similar bound for Jacobian pairs whose degrees are not
multiples of each other \cite[Definition~4.3, Proposition~5.14 and
Theorem~7.6]{GGV}. Our proof of \cref{lem:edge-arithmetic} averages over roots
of unity and needs only \cref{lem:edge-equation,lem:normal-form}. It also gives
the case $a=1$, which \cref{sec:reductions} uses and these sources do not
state.

\subsection{Outline}\label{subsec:outline}
\Cref{sec:edges} puts a Keller map with two
directions into a normal form and studies the first edge.
\Cref{sec:potentials} counts the degrees of Hamiltonian potentials for these maps with
fixed numerical data, \cref{sec:reductions} treats two cases where this count
is too weak, and \cref{sec:upper} proves the upper bound of \cref{thm:bounds}.
\Cref{sec:symmetry} proves \cref{thm:symmetry} and the lower bound, and
\cref{sec:questions} shows that an upper bound of order $o(d)$ would prove
the plane Jacobian conjecture and states two questions.

\subsection{Notation}\label{subsec:notation}
\Cref{tab:notation} lists the symbols used in several sections. As in
\cite{Dim}, a map has \emph{two directions} if a leading form has two distinct
linear factors.

\begin{table}[ht]
\caption{Symbols used in several sections}\label{tab:notation}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.55\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}@{}}
\toprule
Symbol & Meaning & Defined in\\
\midrule
$J_d$, $G_d$ & maps $F$ of $\mathbb C^2$ with $\det DF=1$ and $\deg F\le d$; the automorphisms among them & \cref{sec:intro}\\
$J_d^0$, $G_d^0$ & the maps in $J_d$ and $G_d$ with $F(0)=0$ and $DF(0)=I_2$ & \cref{subsec:results}\\
$P_i$ & the homogeneous part of degree $i$ of a polynomial $P$ & \cite{Dim}\\
$[P,Q]$ & $P_xQ_y-P_yQ_x$ & \cite{Dim}\\
$f_1\sim f_2$ & $f_1=cf_2$ for a nonzero constant $c$ & \cref{subsec:notation}\\
$\ell_{\rho,\sigma}(P)$, $v_{\rho,\sigma}(P)$ & the weighted leading form and the largest weight of $P$ for the weight vector $(\rho,\sigma)$ & \cref{subsec:edge-weights}\\
$P$, $Q$; $p_0$, $q_0$ & the pair of the normal form; the coefficients of $x^A$ in $P$ and of $x^{aj}$ in $Q$ & \cref{lem:normal-form}(a), (b)\\
$h,a,b,g,j$; $A,B,e$ & the data of a map with two directions; $A=ag$, $B=bg$, $d=hg$, $e=hj$ & \cref{lem:normal-form}(a)\\
$(\rho,\sigma)$, $\omega$ & a weight vector, from \cref{lem:normal-form}(c) on that of the first edge; $\omega=\rho a+\sigma b$ & \cref{subsec:edge-weights}, \cref{lem:normal-form}(c)\\
$L$, $E$ & the index and the edge polynomial, with $\ell_{\rho,\sigma}(P)\sim E^{g/L}$ & \cref{lem:normal-form}(d)\\
$\mu$, $\tau$ & $(b-a)/\omega$ and $(\rho+\sigma)/\omega$ & \cref{lem:edge-arithmetic}\\
$k$ & the degree of a Hamiltonian potential is $hk$ & \cref{sec:potentials}\\
\bottomrule
\end{tabular}
\end{table}

Throughout the paper, fields have characteristic zero. We use
\cite[Lemmas~2.1, 2.3 and~3.1]{Dim}, stated over $\mathbb C$, over every such
field $\Bbbk$. The polynomials involved and the linear factors of their leading
forms are defined over a finitely generated extension of $\mathbb Q$, which
embeds into $\mathbb C$. The conclusions that we use, on proportionality,
multiplicities, degrees and potentials, do not change under field extension.

\subsection{AI disclosure}
This paper was prepared with the help of GPT-6.3 Astra, Claude Opus 5.5 and
Claude Fable 5.2.

\section{Normal form and the first edge}\label{sec:edges}
We put a Keller map with two directions into a normal form and study the
first edge of the Newton polygon of its first component.

\subsection{Weights and the edge equation}\label{subsec:edge-weights}
We fix weights and prove a differential equation for weighted leading forms.

Let $\rho>0$ and $\sigma$ be integers, and call $(\rho,\sigma)$ a \emph{weight vector}. The \emph{weight} of a monomial
$x^{i_1}y^{i_2}$ is $\rho i_1+\sigma i_2$, and a polynomial is \emph{weighted
homogeneous} if all its terms have the same weight. For a nonzero polynomial
$P$, let $v_{\rho,\sigma}(P)$ be the largest weight of a term of $P$. The
\emph{weighted leading form} $\ell_{\rho,\sigma}(P)$ is the sum of the terms of
$P$ of weight $v_{\rho,\sigma}(P)$, as in \cite[Section~2.3]{Dim}. Since
$\partial_x$ and $\partial_y$ lower the weight of a monomial by $\rho$ and
$\sigma$, the bracket of weighted homogeneous polynomials of weights $v_1$ and
$v_2$ is zero or weighted homogeneous of weight $v_1+v_2-(\rho+\sigma)$. Hence
every term of $[P,Q]$ has weight at most
$v_{\rho,\sigma}(P)+v_{\rho,\sigma}(Q)-(\rho+\sigma)$, and the part of $[P,Q]$
of this weight is $[\ell_{\rho,\sigma}(P),\ell_{\rho,\sigma}(Q)]$.

\begin{lemma}\label{lem:euler}
Let $\Bbbk$ be a field of characteristic zero, and let $f_1,f_2\in\Bbbk[x,y]$ be
nonzero polynomials, weighted homogeneous for the weight vector $(\rho,\sigma)$
with $\rho>0$, of nonzero weights $v_1,v_2$. If $[f_1,f_2]=0$, then
\begin{equation}\label{eq:euler}
 f_2^{v_1}/f_1^{v_2}\in\Bbbk^\times .
\end{equation}
\end{lemma}

\begin{proof}
We have $df_1\wedge df_2=0$. Contracting with the weighted Euler field
$\rho x\partial_x+\sigma y\partial_y$ gives $v_1f_1\,df_2=v_2f_2\,df_1$, so
$d(f_2^{v_1}/f_1^{v_2})=0$. In characteristic zero, a rational function with
zero differential is constant.
\end{proof}

Since $\rho\ne0$, two distinct monomials of the same weight have distinct
exponents of $y$. The \emph{top point} of a nonzero weighted homogeneous
polynomial is the point of its support with the largest exponent of $y$.
The top point of a product is the sum of the top points of the factors,
because the product of the terms at the top points cannot cancel. If
$\gcd(\rho,\sigma)=1$, two points of the same weight differ by an integer
multiple of $(\sigma,-\rho)$.

\cite[Lemma~2.2]{Dim} gives the case of weight vectors with $\sigma>0$. We need
weight vectors with $\sigma\le0$. Makar-Limanov has the equation of
\cref{lem:edge-equation} for every weight vector at which $P$ has nonzero
weight \cite[equation~(1)]{MakarLimanov},
and the proof below avoids fractional powers.

\begin{lemma}\label{lem:edge-equation}
Let $\Bbbk$ be a field of characteristic zero, and let $P,Q\in\Bbbk[x,y]$
satisfy $[P,Q]=1$. Let $\rho,\sigma$ be coprime integers with $\rho>0\ge\sigma$
and $\rho+\sigma>0$, and suppose that $v_{\rho,\sigma}(P)>0$. Put
$p(z)=\ell_{\rho,\sigma}(P)(1,z)\in\Bbbk[z]$ and
$\nu=(\rho+\sigma)/v_{\rho,\sigma}(P)$. Then
\[
 P(w^\rho,w^\sigma z)=w^{v_{\rho,\sigma}(P)}p(z)
 +\text{terms of lower degree in }w,
\]
and there is a polynomial $U\in\Bbbk[z]$ with
\begin{equation}\label{eq:edge-ode}
 \frac{dU}{dz}-\frac{\nu U}{p}\frac{dp}{dz}=1.
\end{equation}
Moreover, the following hold, where $U$ is any polynomial solution of
\eqref{eq:edge-ode}.
\begin{enumerate}
\item At every root $z_0\in\bar\Bbbk$ of $p$ of multiplicity $m$, we have
 $U(z_0)=0$ and $(1-\nu m)\frac{dU}{dz}(z_0)=1$. In particular,
 $\nu m\ne1$, and each distinct root of $p$ is a simple root of $U$.
\item If $p$ has at least two distinct roots in $\bar\Bbbk$, then
 $\deg U=\nu\deg p$.
\item No polynomial $f\in\bar\Bbbk[z]$ with at least two distinct roots
 satisfies $\nu\frac{dp/dz}{p}=\frac{df/dz}{f}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We obtain $U$ as the coefficient of $w^{-1}$ in a Laurent series built from
$P$ and $Q$ after the substitution, and then exclude poles.
The substitution sends $x^{i_1}y^{i_2}$ to
$w^{\rho i_1+\sigma i_2}z^{i_2}$, and distinct monomials of the same weight
have distinct exponents of $y$. This gives the expansion, with $p\ne0$.

Let $\mathcal L=\Bbbk(z)((w^{-1}))$ be the field of formal Laurent series in
$w^{-1}$ with coefficients in $\Bbbk(z)$. Let $\partial_w$ be the termwise
derivative and $\partial_z$ the coefficientwise derivative. They commute, and
for $\Theta\in\mathcal L$ the coefficient
$\mathop{\mathrm{coeff}}\nolimits_{w^{-1}}\partial_w\Theta$ of $w^{-1}$ in
$\partial_w\Theta$ is zero. Put $\Pi=P(w^\rho,w^\sigma z)$ and
$\Psi=Q(w^\rho,w^\sigma z)$, which lie in $\Bbbk[z][w,w^{-1}]$. The chain rule
for $x=w^\rho$ and $y=w^\sigma z$ gives
\[
 \Pi_w\Psi_z-\Pi_z\Psi_w=\rho w^{\rho+\sigma-1}[P,Q](w^\rho,w^\sigma z)
 =\rho w^{\rho+\sigma-1}.
\]
Write $\Pi=w^{v_{\rho,\sigma}(P)}p\,(1+\varepsilon)$ with
$\varepsilon\in w^{-1}\Bbbk[z,p^{-1}][w^{-1}]$, and define
$\Phi=w^{-(\rho+\sigma)}(1+\varepsilon)^{-\nu}\in\mathcal L$ by the binomial
series. Since $1+\varepsilon=\Pi/(w^{v_{\rho,\sigma}(P)}p)$ and
$\rho+\sigma=\nu v_{\rho,\sigma}(P)$,
\[
 \Phi_w=-\nu\Phi\frac{\Pi_w}{\Pi},\qquad
 \Phi_z=-\nu\Phi\Bigl(\frac{\Pi_z}{\Pi}-\frac{dp/dz}{p}\Bigr).
\]
By the Leibniz rule, the terms with $\Pi_{wz}$ cancel on the left side of the
next display, and substituting $\Phi_w$ and $\Phi_z$ gives
\[
 \Bigl(\partial_z-\nu\frac{dp/dz}{p}\Bigr)(\Psi\Pi_w\Phi)
 -\partial_w(\Psi\Pi_z\Phi)
 =(\Pi_w\Psi_z-\Pi_z\Psi_w)\Phi
 =\rho w^{-1}(1+\varepsilon)^{-\nu}.
\]
The right side is $\rho w^{-1}$ plus terms of lower degree in $w$. Take the
coefficient of $w^{-1}$ on both sides. This operation commutes with
$\partial_z$ and with multiplication by elements of $\Bbbk(z)$, and it
annihilates $\partial_w(\Psi\Pi_z\Phi)$. Hence
$U=\rho^{-1}\mathop{\mathrm{coeff}}\nolimits_{w^{-1}}(\Psi\Pi_w\Phi)\in\Bbbk(z)$ satisfies
\eqref{eq:edge-ode}.

At a pole $z_0\in\bar\Bbbk$ of $U$ of order $r_1\ge1$, the leading
coefficient of the left side of \eqref{eq:edge-ode} is that of $U$ times
$-r_1-\nu\mathop{\mathrm{ord}}\nolimits_{z_0}p\ne0$, whereas the right side
is regular. So $U$ has no poles in $\bar\Bbbk$, and
$U\in\Bbbk(z)\cap\bar\Bbbk[z]=\Bbbk[z]$.

(a) Note that $\nu>0$. Near a root $z_0$ of $p$ of multiplicity $m$, we have
$(dp/dz)/p=m/(z-z_0)+r(z)$ with $r$ regular at $z_0$. Multiplying
\eqref{eq:edge-ode} by $z-z_0$ and putting $z=z_0$ gives $\nu mU(z_0)=0$, so
$U(z_0)=0$. Write $U=(z-z_0)U_1$. Then $\nu U(dp/dz)/p$ takes the value
$\nu mU_1(z_0)=\nu m\,\frac{dU}{dz}(z_0)$ at $z_0$, and \eqref{eq:edge-ode}
at $z_0$ gives $(1-\nu m)\frac{dU}{dz}(z_0)=1$. The other assertions
of~(a) follow.

(b) By~(a), $U$ vanishes at two distinct points. It is nonzero by
\eqref{eq:edge-ode}, so $u=\deg U\ge2$. Let $n=\deg p$. In
$p\,dU/dz-\nu U\,dp/dz=p$, the coefficient of $z^{n+u-1}$ on the left is
$(u-\nu n)$ times the product of the leading coefficients of $p$ and $U$. Since
$n+u-1>n$, it vanishes, so $u=\nu n$.

(c) Suppose that a polynomial $f$ as in~(c) exists. Then \eqref{eq:edge-ode} reads
$dU/dz-U(df/dz)/f=1$, that is, $d(U/f)/dz=1/f$. Thus $I=U/f$ is a rational
antiderivative of $1/f$, and $1/f$ has zero residue at every root of $f$.
A simple root $\beta$ of $f$ would give the residue
$1/\frac{df}{dz}(\beta)\ne0$, so every root of $f$ has multiplicity at least
two. At a root of multiplicity $m\ge2$, the function $1/f$ has a pole of order
$m$, so $I$ has a pole of order $m-1$. Hence the poles of $I$ in $\bar\Bbbk$
have total order $\deg f$ minus the number of distinct roots of $f$. This
total is at most $\deg f-2$, since $f$ has at least two distinct roots. At infinity, $dI/dz=1/f$ has a zero of order $\deg f$.
So $I$ is regular at infinity, and $I-I(\infty)$ is a nonconstant rational
function with a zero of order $\deg f-1$ there. A nonconstant rational function
on $\mathbb P^1$ has as many zeros as poles, counted with multiplicity, and
$I-I(\infty)$ has the same poles as $I$. This is impossible, since
$\deg f-1>\deg f-2$.
\end{proof}

\subsection{Normal form}\label{subsec:normal-form}
We now normalize a Keller map with two directions and locate the first edge.
The \emph{Newton polygon} of a polynomial is the convex hull of its support in
$\mathbb R^2$. If the support of $P$ lies in $[0,A]\times[0,B]$ and contains
$(A,B)$, then $(A,B)$ is a vertex of the Newton polygon of $P$. The
\emph{first edge} of $P$ is the edge at $(A,B)$, if there is one, on which
the weight for some weight vector $(\rho,\sigma)$ with $\rho>0\ge\sigma$ is
largest. \Cref{lem:normal-form}(c) shows that it exists for the maps that we
study.

\begin{lemma}\label{lem:normal-form}
Let $\Bbbk$ be an algebraically closed field of characteristic zero, and let
$F=(F_1,F_2)\in\Bbbk[x,y]^2$ satisfy $[F_1,F_2]=1$ and $\deg F=d\ge2$. Suppose
that $F$ has two directions. Replace $F$ by
$(F_2,-F_1)$ if $\deg F_1<d$. Then there is $\gamma_0\in\Bbbk$ with
$\deg(F_2-\gamma_0F_1)<d$. Put $P=F_1$ and $Q=F_2-\gamma_0F_1$, so that
$[P,Q]=1$, and let $e=\deg Q$. The following hold.
\begin{enumerate}
\item There are coprime integers $1\le a<b$ and integers $g,j$ with $1\le j<g$.
 With $h=a+b$, $A=ag$ and $B=bg$, we have $d=hg$ and $e=hj$. In
 suitable linear coordinates obtained from the standard ones by a
 linear change with determinant one, $P_d\sim x^Ay^B$ and
 $Q_e\sim(x^ay^b)^j$. The partial
 degrees are $\deg_xP=A$, $\deg_yP=B$, $\deg_xQ=aj$ and
 $\deg_yQ=bj$.
\item Let $p_0,q_0\in\Bbbk[y]$ be the coefficients of $x^A$ in $P$ and of
 $x^{aj}$ in $Q$. Then $\deg p_0=B$, $\deg q_0=bj$ and $p_0^j\sim q_0^g$. After
 a translation in $y$, the roots of $p_0$, counted with multiplicity, have sum
 zero.
\item In the coordinates of~(b), there are coprime integers $\rho,\sigma$ with
 $\rho>0\ge\sigma$ and $\rho+\sigma>0$ for which one of the following holds:
 either $(\rho,\sigma)=(1,0)$ and $p_0$ has at least two distinct roots, or
 $\sigma\le-1$, $p_0\sim y^B$ and $-\sigma/\rho<a/b$. The integer
 $\omega=\rho a+\sigma b$ is positive, $v_{\rho,\sigma}(P)=g\omega$ and
 $v_{\rho,\sigma}(Q)=j\omega$. The top points of $\ell_{\rho,\sigma}(P)$ and $\ell_{\rho,\sigma}(Q)$ are
 $(A,B)$ and $(aj,bj)$. Moreover,
 $[\ell_{\rho,\sigma}(P),\ell_{\rho,\sigma}(Q)]=0$ and
 $\ell_{\rho,\sigma}(P)^j\sim\ell_{\rho,\sigma}(Q)^g$, neither form is a
 monomial, and the support of $\ell_{\rho,\sigma}(P)$ is the part of the
 support of $P$ on the first edge of $P$.
\item Let $L$ be the least positive integer $i$ for which
 $\ell_{\rho,\sigma}(P)^i$ is a $g$-th power up to a scalar. For every positive
 integer $i$, the power $\ell_{\rho,\sigma}(P)^i$ is a $g$-th power up to a
 scalar if and only if $L\mid i$. Moreover, $L\mid g$, $L\mid j$, and
 $\ell_{\rho,\sigma}(P)\sim E^{g/L}$ for a weighted homogeneous polynomial $E$
 with top point $(aL,bL)$. Every other point of the support of $E$ is
 $(aL+n\sigma,bL-n\rho)$ with an integer $n\ge1$, and there is at least one.
 In particular, $\rho\le bL$ and $-\sigma\le aL$.
\item Parts~(a) and~(b) hold over every field $\Bbbk$ of characteristic zero that
contains the coefficients of the two linear factors, and the coordinate change
and the translation are then defined over $\Bbbk$.
\end{enumerate}
\end{lemma}

By unique factorization, $E$ is determined up to a scalar. We call it the
\emph{edge polynomial} of $P$, and we call $L$ the \emph{index} of $P$. \Cref{fig:first-edge} shows the first edge in the
two cases of \cref{lem:normal-form}(c).

\begin{proof}
(a) The exchange preserves the bracket. If both components have degree $d$,
\cite[Lemma~2.1]{Dim} makes their parts of degree $d$ proportional, so
$\gamma_0$ exists. By the same lemma, $P_d$ has the linear factors of the
given leading form. By \cite[Lemma~2.3]{Dim} applied to $P$, we have
$P_d\sim X^AY^B$ for linear forms $X,Y$ and distinct $A,B$, with
$\deg_XP=A$ and $\deg_YP=B$. Order $X$ and $Y$ so that $A<B$. Put $g=\gcd(A,B)$, $a=A/g$ and
$b=B/g$. The coordinates $x=X$ and $y=Y/\Delta$, where $\Delta$ is the
determinant of the coefficient matrix of $(X,Y)$, differ from the standard ones
by a linear change with determinant one, and $P_d\sim x^Ay^B$. Then
$h=a+b\ge3$.

Since $[P,Q]=1$, the polynomial $Q$ is not constant. The part of $[P,Q]$ of
degree $d+e-2>0$ is $[P_d,Q_e]$, and it vanishes. Hence \eqref{eq:euler} for
the weight vector $(1,1)$ gives $Q_e^{d}\sim P_d^{e}\sim(x^ay^b)^{ge}$. By unique
factorization, $Q_e\sim x^{i_1}y^{i_2}$ with $hi_1=ae$ and
$hi_2=be$. Since $\gcd(a,h)=1$, it follows that $h\mid e$ and
$Q_e\sim(x^ay^b)^j$ with $j=e/h$. Here, $1\le j<g$ because $1\le e<d$. Since
$e\ge h\ge3$, \cite[Lemma~2.3]{Dim} applies to $Q$ and gives its partial
degrees.

(b) The support of $P$ lies in $[0,A]\times[0,B]$ and contains $(A,B)$, so
$\deg p_0=B$. The support of $Q$ lies in $[0,aj]\times[0,bj]$ and contains
$(aj,bj)$, so $\deg q_0=bj$. The coefficient of
$x^{a(g+j)-1}$ in $[P,Q]$ is
$Ap_0\,dq_0/dy-aj\,q_0\,dp_0/dy$. Since $a(g+j)-1\ge1$ and $[P,Q]=1$, it
vanishes, so $q_0^g/p_0^j$ has zero derivative, and $p_0^j\sim q_0^g$.
A translation in $y$ changes
neither the parts of top degree nor the partial degrees, and it replaces
$p_0,q_0$ by their translates.

(c) If $p_0$ has at least two distinct roots, take $(\rho,\sigma)=(1,0)$. The
weight is then the exponent of $x$, so $\omega=a$,
$\ell_{1,0}(P)=x^Ap_0(y)$ and $\ell_{1,0}(Q)=x^{aj}q_0(y)$. Otherwise, $p_0$ is
a power of a linear polynomial, and the translation of~(b) gives
$p_0\sim y^B$. Then $q_0\sim y^{bj}$, because $q_0^g\sim p_0^j$.

In the second case, we take for $-\sigma/\rho$ the least ratio at which a further point of the support of $P$ or $Q$ reaches the weight of $(A,B)$ or $(aj,bj)$, respectively. Every point $(i_1,i_2)\ne(A,B)$ of the support of $P$ has
$i_1<A$, because $i_1\le A$, $i_2\le B$ and $p_0$ is a monomial. For coprime
$\rho>0>\sigma$, the weight of such a point is at least that of $(A,B)$
exactly when $i_2<B$ and $-\sigma/\rho\ge(A-i_1)/(B-i_2)$. The same holds for
$Q$ with $(aj,bj)$ in place of $(A,B)$. The restrictions $P(x,0)$ and
$Q(x,0)$ are not both constant, since otherwise $P_x$ and $Q_x$ vanish on
$y=0$, and then so does $[P,Q]$. So a point $(i_1,0)$ with $i_1\ge1$ lies in
the support of $P$ or $Q$, and its ratio $(A-i_1)/B$ or $(aj-i_1)/(bj)$ is
less than $a/b$. Hence the ratios $(A-i_1)/(B-i_2)$ over the points of $P$ with
$i_2<B$, together with the ratios $(aj-i_1)/(bj-i_2)$ over the points of $Q$
with $i_2<bj$, form a nonempty finite set. Its least element lies strictly
between $0$ and $a/b$. Write it as $-\sigma/\rho$ with coprime
$\rho>0>\sigma$. Then $-\sigma/\rho<a/b<1$, so $\rho+\sigma>0$ and
$\omega>0$. For the weight vector $(\rho,\sigma)$, the points $(A,B)$ and $(aj,bj)$
attain the largest weights, and at least one of the weighted leading forms has
a second term.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>={Stealth[length=4pt]},font=\footnotesize,
  pt/.style={circle,fill,inner sep=0pt,minimum size=3pt}]
\begin{scope}[x=0.34cm,y=0.34cm]
\fill[black!12] (0,0) rectangle (8,16);
\draw[->] (0,0)--(10.5,0) node[below] {$i_1$};
\draw[->] (0,0)--(0,17.5) node[left] {$i_2$};
\node[below] at (0,0) {$0$};
\node[below] at (8,0) {$8$};
\node[left] at (0,16) {$16$};
\draw[very thick] (8,0)--(8,16);
\foreach \k in {0,...,14,16} \node[pt] at (8,\k) {};
\node[above] at (8,16) {$(A,B)$};
\draw[->,thick] (8.3,8.5)--(11,8.5) node[above] {$(1,0)$};
\node at (4,-3.2) {(a)};
\end{scope}
\begin{scope}[shift={(6cm,0)},x=0.34cm,y=0.34cm]
\fill[black!12] (0,0)--(2,0)--(6,12)--(0,12)--cycle;
\draw[densely dashed] (2,0)--(6,0)--(6,12);
\draw[->] (0,0)--(7.6,0) node[below] {$i_1$};
\draw[->] (0,0)--(0,13.1) node[left] {$i_2$};
\node[below] at (0,0) {$0$};
\node[below] at (2,0) {$2$};
\node[below] at (6,0) {$6$};
\node[left] at (0,12) {$12$};
\draw[very thick] (2,0)--(6,12);
\foreach \k in {0,...,4} \node[pt] at (2+\k,3*\k) {};
\node[above] at (6,12) {$(A,B)$};
\draw[->,thick] (4.24,5.92)--(6.09,5.30) node[below right=-1pt] {$(3,-1)$};
\node at (3,-3.2) {(b)};
\end{scope}
\end{tikzpicture}
\caption{The first edge of $P$ (thick) in the two cases of
\cref{lem:normal-form}(c), in the coordinates of \cref{lem:normal-form}(b),
drawn to scale. The support of $P$ lies in the shaded region, the part of the
rectangle $[0,A]\times[0,B]$ where the weight is at most $v_{\rho,\sigma}(P)$.
The dots are the points of the support on the first edge, and the arrow is the
weight vector $(\rho,\sigma)$. (a)~The case $(\rho,\sigma)=(1,0)$, for
$(a,b,g,j)=(1,2,8,4)$, $L=2$ and $p_0\sim(y+3)^4(y-1)^{12}$. The point $(A,B-1)$ is missing because
the roots of $p_0$ have sum zero. (b)~The case $\sigma\le-1$, for
$(a,b,g,j)=(1,2,6,3)$, $L=3$, $(\rho,\sigma)=(3,-1)$ and
$\ell_{\rho,\sigma}(P)\sim x^2(xy^3-1)^4$. Both choices satisfy the conclusions of
\cref{lem:edge-equation,lem:normal-form,lem:index}, and~(b) those of
\cref{lem:edge-arithmetic}. They illustrate these conclusions only, since no
Keller map with these data is known.}
\label{fig:first-edge}
\end{figure}

In both cases, $v_{\rho,\sigma}(P)=g\omega$ and $v_{\rho,\sigma}(Q)=j\omega$,
and these are positive. Every term $x^{i_1}y^{i_2}$ of
$\ell_{\rho,\sigma}(P)$ has $\rho i_1=g\omega-\sigma i_2>0$, so $x$ divides
$\ell_{\rho,\sigma}(P)$, and likewise $\ell_{\rho,\sigma}(Q)$. If
$[\ell_{\rho,\sigma}(P),\ell_{\rho,\sigma}(Q)]$ were nonzero, it would be the
part of $[P,Q]=1$ of weight $(g+j)\omega-(\rho+\sigma)$, so it would equal $1$.
But $x$ divides the $y$-derivatives of both forms, hence their bracket.
So the bracket vanishes, and \eqref{eq:euler} with the weights $g\omega$ and
$j\omega$ gives
$(\ell_{\rho,\sigma}(Q)^g/\ell_{\rho,\sigma}(P)^j)^\omega\in\Bbbk^\times$.
A rational function with a constant power is constant, because $\Bbbk$ is
algebraically closed in $\Bbbk(x,y)$. Hence
$\ell_{\rho,\sigma}(Q)^g\sim\ell_{\rho,\sigma}(P)^j$. If one of the two
forms were a monomial, unique factorization would make the other one a
monomial as well. So neither is a monomial.

The points of the support of $\ell_{\rho,\sigma}(P)$ are
$(A+n\sigma,B-n\rho)$ with integers $n$. Here $n\ge0$, because $\rho>0$ and
$\deg_yP=B$. So $(A,B)$ is the top point, and the same argument, with $(aj,bj)$
and $\deg_yQ=bj$ in place of $(A,B)$ and $\deg_yP=B$, applies to
$\ell_{\rho,\sigma}(Q)$. Since $\ell_{\rho,\sigma}(P)$ is not a monomial and
$\rho>0\ge\sigma$, its support is the part of the support of $P$ on the first
edge.

(d) The irreducible factors of the weighted homogeneous polynomial
$\ell_{\rho,\sigma}(P)$ are weighted homogeneous. Indeed, the parts of largest
and of smallest weight of a product are the products of those of the factors,
so a product is weighted homogeneous only if each factor is. Write
$\ell_{\rho,\sigma}(P)=\lambda\prod_{t=1}^{r_0}f_t^{m_t}$ with pairwise
non-associate irreducible $f_t$. By unique factorization,
$\ell_{\rho,\sigma}(P)^i$ is a $g$-th power up to a scalar exactly when
$g\mid im_t$ for all $t$. This holds if and only if
$g\mid i\gcd(m_1,\dots,m_{r_0})$, that is, if and only if
$g/\gcd(g,m_1,\dots,m_{r_0})$ divides $i$. So the positive
integers $i$ in question are the multiples of this number, which is therefore
$L$. In particular, $L\mid g$. Since
$\ell_{\rho,\sigma}(P)^j\sim\ell_{\rho,\sigma}(Q)^g$, we also get $L\mid j$.

The integer $g/L$ divides every $m_t$. Put $E=\prod_tf_t^{m_tL/g}$. Then
$\ell_{\rho,\sigma}(P)\sim E^{g/L}$, and $E$ is weighted homogeneous. Its top
point, multiplied by $g/L$, is the top point $(A,B)$ of
$\ell_{\rho,\sigma}(P)$, so it is $(aL,bL)$. The other points of the support
of $E$ have smaller exponents of $y$, so they are $(aL+n\sigma,bL-n\rho)$ with
$n\ge1$. There is at least one of them because $\ell_{\rho,\sigma}(P)$ is not
a monomial. Since the coordinates of these points are nonnegative,
$\rho\le bL$ and $-\sigma\le aL$.

(e) Let $\Bbbk$ be as in~(e). The lemmas of \cite{Dim} used in~(a) hold over
$\Bbbk$ (\cref{subsec:notation}). In~(a), $\gamma_0$ is a ratio of
coefficients of $F$, and the coordinates $x=X$ and $y=Y/\Delta$ are defined
over $\Bbbk$ because $X$ and $Y$ are. The translation of~(b) moves $y$ by the
sum of the roots of $p_0$ divided by $B$, which is a ratio of two coefficients
of $p_0\in\Bbbk[y]$. So every step of~(a) and~(b) takes place over $\Bbbk$.
\end{proof}

\subsection{Arithmetic of the first edge}\label{subsec:edge-arithmetic}
We show that the first edge satisfies two divisibility relations and that $L\ge2$.

\begin{lemma}\label{lem:edge-arithmetic}
Let $P,Q,a,b,\rho,\sigma,\omega$ and $L$ be as in
\cref{lem:normal-form}, and suppose that $\sigma\le-1$. Then $\omega$ divides
$b-a$ and $\rho+\sigma$. The positive integers $\mu=(b-a)/\omega$ and
$\tau=(\rho+\sigma)/\omega$ satisfy
\begin{equation}\label{eq:edge-relations}
 a\tau=1-\sigma\mu,\qquad b\tau=1+\rho\mu,
\end{equation}
and $L\nmid\tau$ and $\tau\le L\mu-1$. Every polynomial solution $U$ of \eqref{eq:edge-ode} for $P$ and the weight
vector $(\rho,\sigma)$ has degree $b\tau$. If $a=1$, then moreover $-\sigma\le L-1$
and $\tau\le1+(L-1)\mu$.
\end{lemma}

\begin{proof}
The idea is that $p=\ell_{\rho,\sigma}(P)(1,z)$ is invariant up to a scalar
under $z\mapsto\zeta z$ for $\rho$-th roots of unity $\zeta$, which forces
$\deg U\equiv1\pmod\rho$. By \cref{lem:normal-form}(d), the points of the
support of $E$ are $(aL+n\sigma,bL-n\rho)$ with $0\le n\le n_0$, where
$n_0\ge1$ is the largest $n$ with a nonzero coefficient. Hence
\[
 E(1,z)=z^{bL-n_0\rho}E_0(z^\rho)
\]
with $E_0\in\Bbbk[z]$ of degree $n_0$ and $E_0(0)\ne0$. Since
$\rho>-\sigma\ge1$, a nonzero root of $E_0$ gives $\rho\ge2$ distinct roots
of $E(1,z)$. So $p\sim E(1,z)^{g/L}$ has at least two distinct roots. By
\cref{lem:edge-equation}(b), every polynomial solution $U$ of
\eqref{eq:edge-ode} has degree
\[
 \deg U=\nu\deg p=\frac{\rho+\sigma}{g\omega}\,B=\frac{b(\rho+\sigma)}{\omega}.
\]

Let $\zeta\in\Bbbk$ be a $\rho$-th root of unity. The exponents of $z$ in $p$
are congruent to $B$ modulo $\rho$, so $p(\zeta z)=\zeta^Bp(z)$ and
$\frac{dp}{dz}(\zeta z)/p(\zeta z)=\zeta^{-1}\frac{dp}{dz}(z)/p(z)$. Hence, if
$U$ solves \eqref{eq:edge-ode}, so does $z\mapsto\zeta^{-1}U(\zeta z)$. The
average $\bar U$ of these $\rho$ solutions is a polynomial solution with
$\bar U(\zeta z)=\zeta\bar U(z)$ for all $\zeta$. Only exponents congruent to
$1$ modulo $\rho$ occur in $\bar U$, and $\deg\bar U=\deg U$. So $\deg U$ is
an integer with $\deg U\equiv1\pmod\rho$.

The identity $b(\rho+\sigma)-\omega=\rho(b-a)$ gives
$\deg U-1=\rho(b-a)/\omega$. Thus $(\deg U-1)/\rho=(b-a)/\omega$ is an
integer, that is, $\omega\mid b-a$. The identities
\[
 a(\rho+\sigma)=\omega-\sigma(b-a),\qquad b(\rho+\sigma)=\omega+\rho(b-a)
\]
then give $\omega\mid a(\rho+\sigma)$ and $\omega\mid b(\rho+\sigma)$. Since
$\gcd(a,b)=1$, we get $\omega\mid\rho+\sigma$. Dividing by $\omega$ gives
\eqref{eq:edge-relations}, and $\deg U=b\tau$.

Suppose that $L\mid\tau$. Then $f=E(1,z)^{\tau/L}$ is a polynomial with at
least two distinct roots, and
\[
 \nu\frac{dp/dz}{p}=\frac{\rho+\sigma}{g\omega}\cdot\frac gL\cdot
 \frac{dE(1,z)/dz}{E(1,z)}=\frac{df/dz}{f},
\]
contrary to \cref{lem:edge-equation}(c). So $L\nmid\tau$. From $\rho\le bL$
and \eqref{eq:edge-relations}, we get $b\tau\le1+bL\mu$. Since $\tau$ is an
integer and $b\ge2$, this gives $\tau\le L\mu$, and $L\nmid\tau$ excludes
equality.

If $a=1$, then $\rho=-\sigma b+\omega\le bL$ gives $-\sigma\le L-\omega/b$,
so $-\sigma\le L-1$. Then $\tau=1-\sigma\mu\le1+(L-1)\mu$ by
\eqref{eq:edge-relations}.
\end{proof}

\begin{lemma}\label{lem:index}
Let $F,d,a,g,\sigma$ and $L$ be as in \cref{lem:normal-form}.
\begin{enumerate}
\item If $a\ge2$, then $\sigma\le-1$.
\item $L\ge2$ and $g\ge2L$. In particular, $g\ge4$ and $d\ge12$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose that $\sigma=0$, so that $(\rho,\sigma)=(1,0)$. In
\cref{lem:edge-equation} for this weight vector, $p=p_0(z)$,
$v_{1,0}(P)=A$ and $\nu=1/A$, and $p_0$ has at least two distinct roots. By
\cref{lem:edge-equation}(b), a polynomial solution $U$ of
\eqref{eq:edge-ode} has $\deg U=B/A=b/a$. This is not an integer when
$a\ge2$, since $\gcd(a,b)=1$.

(b) If $\sigma\le-1$, then $L\nmid\tau$ by \cref{lem:edge-arithmetic}, so
$L\ge2$. If $\sigma=0$, then $a=1$ by~(a), so $\omega=1$ and $\nu=1/g$.
Suppose that $L=1$. Then $f=E(1,z)$ satisfies $p\sim f^g$ by
\cref{lem:normal-form}(d), so
$\nu\,(dp/dz)/p=(df/dz)/f$. Moreover, $f$ has at least two distinct roots,
because $p=p_0$ has. This contradicts \cref{lem:edge-equation}(c). So $L\ge2$.
By \cref{lem:normal-form}(d), $L\mid j$, $L\mid g$ and $j<g$, so $g/L\ge2$.
Hence $g\ge2L\ge4$ and $d=hg\ge12$.
\end{proof}
\section{Hamiltonian potentials and the dimension of a stratum}\label{sec:potentials}
We bound the dimension of a family of maps with two directions and fixed
numerical data by the number of possible degrees of the Hamiltonian
potentials of its tangent vectors. The first edge excludes most of these degrees.

\begin{definition}\label{def:stratum}
Let $d\ge2$, and let $F\in J_d^0$ have degree $d$ and two directions. The
\emph{data} of $F$ are the integers $h,a,b,g,j$ attached to $F$ by
\cref{lem:normal-form}(a). A \emph{stratum} of $J_d^0$ is the set of maps in
$J_d^0$ of degree $d$ with two directions and given data. For an irreducible
locally closed subset $Z$ of $J_d^0$, the \emph{generic point} of $Z$ is the map
over the function field $\mathbb C(Z)$ whose coefficients are the coordinate
functions of the coefficient space restricted to $Z$.
\end{definition}

The data are determined by $F$. The multiplicities $A<B$ of the two linear
factors give $g=\gcd(A,B)$, $a=A/g$, $b=B/g$ and $h=a+b$, and $hj$ is the
degree of the polynomial $Q$ of \cref{lem:normal-form}. Since $d=hg$, $a+b=h$
and $1\le j<g$, there are finitely many strata. A polynomial in the
coefficients vanishes at the generic point exactly when it vanishes on $Z$.

\begin{lemma}\label{lem:strata}
Let $d\ge2$. The strata of $J_d^0$ are constructible. Let $Z$ be an
irreducible locally closed subset of $J_d^0$ contained in a stratum. Then the generic point of $Z$
has degree $d$, two directions and the data of the stratum, as a map over an
algebraic closure of $\mathbb C(Z)$.
\end{lemma}

\begin{proof}
Fix a stratum with data $h,a,b,g,j$, and put $A=ag$, $B=bg$ and $e=hj$. Let
$T$ be the set of triples
$(F,M,\gamma_0)\in J_d^0\times\mathrm{SL}_2(\mathbb C)\times\mathbb C$
satisfying the following condition, with $P=F_1$ and $Q=F_2-\gamma_0F_1$. The
polynomial $P\circ M$ has degree $d$ and part of degree $d$ a nonzero multiple
of $x^Ay^B$, and $Q\circ M$ has degree $e$ and part of degree $e$ a nonzero
multiple of $(x^ay^b)^j$. Let $T'$ be the set of the triples with
$\deg F_1<d$ that satisfy this condition with $(F_2,-F_1)$ in place of $F$.
Each condition says that some coefficients of $F$, $P\circ M$ and $Q\circ M$
vanish and that two others do not. So $T$ and $T'$ are locally closed.

For a triple in $T$ or $T'$, the map $F$ has degree $d$, its leading form has
two distinct linear factors with multiplicities $A$ and $B$, and $\deg Q=e$. The data are determined by $F$, so $F$ lies in the stratum.
Conversely, \cref{lem:normal-form}(a) gives a triple in $T$ or $T'$ for every
map in the stratum. So the stratum is the image of $T\cup T'$ under the
projection to $J_d^0$. By Chevalley's theorem
\cite[Chapter~II, Exercise~3.19]{Hartshorne}, the stratum is constructible.

The triples in $T\cup T'$ whose first entry lies in $Z$ form a constructible
set that maps onto $Z$. It is a finite union of irreducible locally closed
subsets of $T$ or $T'$, and the images of these subsets cover $Z$. Since $Z$
is irreducible, the image of one of them, say $T_1$, is dense in $Z$. So
$\mathbb C(Z)$ is a subfield of $\mathbb C(T_1)$, and the generic point of
$T_1$, defined in the same way, is a triple whose first entry is the generic point $F$ of $Z$. The
coefficients that vanish on $T_1$ by the condition vanish at the generic
point of $T_1$. The two that vanish nowhere on $T_1$ are nonzero there. If
$T_1\subset T'$, we form $\gamma_0$, $P$ and $Q$ from $(F_2,-F_1)$. So $F$ has
degree $d$ and $\deg Q=e$ over $\mathbb C(T_1)$, and its leading form has two
distinct linear factors with multiplicities $A$ and $B$ over an algebraic
closure $\overline{\mathbb C(T_1)}$ of $\mathbb C(T_1)$.

The coefficients of $F$ and of its leading form lie in $\mathbb C(Z)$, and so
does $\gamma_0$. Indeed, $\deg Q<d$ says that $\gamma_0$ solves linear
equations with coefficients in $\mathbb C(Z)$, and the solution is unique
because $\deg P=d$. Let $\overline{\mathbb C(Z)}$ be
the algebraic closure of $\mathbb C(Z)$ in $\overline{\mathbb C(T_1)}$. The
factorization of the leading form into linear forms over $\overline{\mathbb C(Z)}$
is also its factorization over $\overline{\mathbb C(T_1)}$. Hence the generic
point has degree $d$ and two directions over $\overline{\mathbb C(Z)}$. Its multiplicities
are $A$ and $B$, and $\deg Q=e$. These numbers give the data
$h,a,b,g,j$.
\end{proof}

\begin{proposition}\label{prop:stratum}
Let $d\ge2$, and let $Z$ be an irreducible locally closed subset of $J_d^0$
contained in a stratum with data $h,a,b,g,j$. Let $\rho,\sigma,\omega$ and $L$ be
integers as in \cref{lem:normal-form}(c) and~(d) for the generic point of
$Z$ over an algebraic closure of $\mathbb C(Z)$. Then
\[
 \dim Z\le\bigl\lvert\lbrace k\in\mathbb Z: 1\le k\le2g,\ L\mid k\text{ or }
 k\omega\le\rho+\sigma\rbrace\bigr\rvert\le\frac{2g}L+(b-a)(L-1).
\]
\end{proposition}

\begin{proof}
As in the proof of \cite[Lemma~3.1]{Dim}, we identify the tangent vectors of
$Z$ at its generic point with Hamiltonian potentials of degrees $hk$, which are defined
below. For $k\omega>\rho+\sigma$, the first edge forces $L\mid k$.

\emph{Derivations.} Let $F=(F_1,F_2)$ be the generic point of $Z$. The
identities $[F_1,F_2]=1$, $F(0)=0$ and $DF(0)=I_2$ hold on $Z$, hence at $F$,
and $F$ has the data $h,a,b,g,j$ by \cref{lem:strata}. Fix a finite extension $\Bbbk$ of
$\mathbb C(Z)$ and an affine map $\phi$ of $\Bbbk^2$ whose linear part
$D\phi$ has determinant one, with the following property. For some
$i\in\lbrace1,2\rbrace$, the polynomial $P=F_i\circ\phi$ satisfies the
conclusions of \cref{lem:normal-form}(a), (c) and~(d) with the given
$\rho,\sigma,\omega,L$. By \cref{lem:normal-form}(e), the field generated over
$\mathbb C(Z)$ by the coefficients of the two linear factors of a leading form
of $F$ has this property. Indeed, parts~(c) and~(d) concern the supports of
$P$ and $Q$ and the factorization of $\ell_{\rho,\sigma}(P)$. Two choices of
the coordinates of~(a) differ by a scaling $(x,y)\mapsto(cx,c^{-1}y)$ with
$c\ne0$, and the translation of~(b) is unique. So two choices of the
coordinates of~(b) also differ by such a scaling. A scaling changes neither the
supports nor the multiplicities of the factors. Hence (c) and~(d) hold with the
same $\rho,\sigma,\omega,L$.

Let $\mathrm{Der}_{\mathbb C}(\Bbbk)$ be the $\Bbbk$-vector space of derivations
of $\Bbbk$ over $\mathbb C$. Its dimension is the transcendence degree of $\Bbbk$
over $\mathbb C$, which is $\dim Z$. Indeed, let $t_1,\dots,t_m$ be a
transcendence basis of $\Bbbk$ over $\mathbb C$. A derivation of
$\mathbb C(t_1,\dots,t_m)$ over $\mathbb C$ is determined by its values at
$t_1,\dots,t_m$, which are arbitrary. It extends uniquely to the finite
extension $\Bbbk$. A derivation $\xi$ acts on
$\Bbbk[x,y]$ through the coefficients, and it commutes with $\partial_x$ and
$\partial_y$. If $\xi F_1=\xi F_2=0$, then $\xi$ vanishes on the coefficients
of $F$, which generate $\mathbb C(Z)$. By the uniqueness of extensions, $\xi$
then vanishes on $\Bbbk$. Applying $\xi$ to $[F_1,F_2]=1$, $F(0)=0$ and
$DF(0)=I_2$ shows that $(\xi F_1,\xi F_2)$ solves the equations obtained by
linearizing these identities at $F$.

\emph{Hamiltonian potentials.} By \cref{subsec:notation}, the proof of
\cite[Lemma~3.1]{Dim} applies over $\Bbbk$. Its paragraph ``From a variation
to a potential'' gives a unique $H_\xi\in\Bbbk[x,y]$, the \emph{Hamiltonian potential} of
$\xi$, called the potential of $\xi$ in \cite{Dim}. It satisfies $H_\xi(0)=0$, $[F_1,H_\xi]=\xi F_1$ and
$[F_2,H_\xi]=\xi F_2$, and its homogeneous parts have degrees between $3$
and $2d$. The map $\xi\mapsto H_\xi$ is $\Bbbk$-linear and
injective. Let $\mathcal H$ be its image, so that
$\dim_{\Bbbk}\mathcal H=\dim Z$. Let $X$ and $Y$ be the linear factors of
$(F_i)_d$ of multiplicities $A$ and $B$. The paragraph ``Counting the possible
leading forms of a potential'' of the same proof shows the following. Every
nonzero $H\in\mathcal H$ has degree $hk$ with $1\le k\le2g$, its part of degree
$hk$ is a nonzero multiple of $(X^aY^b)^k$, and the quotients of the filtration
of $\mathcal H$ by degree have dimension at most one. Hence
\begin{equation}\label{eq:degree-count}
 \dim Z\le\bigl\lvert\lbrace k: \mathcal H\text{ contains an element of degree }hk\rbrace\bigr\rvert .
\end{equation}

\emph{Moving coordinates.} Let $\xi\phi$ be the affine map obtained by applying
$\xi$ to the coefficients of $\phi$, and put $V_\xi=(D\phi)^{-1}\xi\phi$. The
chain rule and $\nabla P=(D\phi)^{\mathsf T}(\nabla F_i)\circ\phi$ give
\[
 \xi P=(\xi F_i)\circ\phi+\nabla P\cdot V_\xi .
\]
The linear part of $V_\xi$ is $(D\phi)^{-1}\xi(D\phi)$, whose trace is
$\xi(\det D\phi)/\det D\phi=0$. So
$V_\xi=(c_1x+c_2y+c_3,\ c_4x-c_1y+c_5)$ with $c_1,\dots,c_5\in\Bbbk$. Put
$B_\xi=c_1xy+c_2y^2/2+c_3y-c_4x^2/2-c_5x$. Then
$((B_\xi)_y,-(B_\xi)_x)=V_\xi$, so $\nabla P\cdot V_\xi=[P,B_\xi]$. Since
$\det D\phi=1$, we have $(\xi F_i)\circ\phi=[F_i,H_\xi]\circ\phi=[P,H_\xi\circ\phi]$.
Hence
\begin{equation}\label{eq:potential-bracket}
 \xi P=[P,K_\xi],\qquad K_\xi=H_\xi\circ\phi+B_\xi .
\end{equation}
Suppose that $\deg H_\xi=hk$ with $k\omega>\rho+\sigma$. Since $\deg B_\xi\le2<3\le hk$, also
$\deg K_\xi=hk$. Since $(F_i)_d\circ D\phi=P_d\sim x^Ay^B$, we have
$X\circ D\phi\sim x$ and $Y\circ D\phi\sim y$. So the part of degree $hk$ of
$K_\xi$ is a nonzero multiple of $(x^ay^b)^k$. A vanishing coefficient of $P$
has derivative zero, so the support of $\xi P$ lies in that of $P$. Hence, for
all weights, either $\xi P=0$ or the largest weight on the support of $\xi P$
is at most that of $P$. For the weight $(\rho,\sigma)$, this reads
\begin{equation}\label{eq:support-bound}
 \xi P=0\quad\text{or}\quad v_{\rho,\sigma}(\xi P)\le v_{\rho,\sigma}(P)=g\omega .
\end{equation}

\emph{The divisibility.} For this $k$, we show that
\begin{equation}\label{eq:first-edge-power}
 v_{\rho,\sigma}(K_\xi)=k\omega,\qquad
 \ell_{\rho,\sigma}(K_\xi)^g\sim\ell_{\rho,\sigma}(P)^k,\qquad L\mid k .
\end{equation}
The monomial $x^{ak}y^{bk}$ has weight $k\omega$ and lies in the support of
$K_\xi$, so $v_{\rho,\sigma}(K_\xi)\ge k\omega>\rho+\sigma$. If
$[\ell_{\rho,\sigma}(P),\ell_{\rho,\sigma}(K_\xi)]$ were nonzero, it would be
the part of $[P,K_\xi]$ of weight
$g\omega+v_{\rho,\sigma}(K_\xi)-(\rho+\sigma)>g\omega$. This contradicts
\eqref{eq:potential-bracket} and \eqref{eq:support-bound}. So this bracket
vanishes, and \eqref{eq:euler} with
the positive weights $g\omega$ and $v_{\rho,\sigma}(K_\xi)$ gives
$\ell_{\rho,\sigma}(K_\xi)^{g\omega}\sim\ell_{\rho,\sigma}(P)^{v_{\rho,\sigma}(K_\xi)}$.
By \cref{lem:normal-form}(c), the top point of $\ell_{\rho,\sigma}(P)$ is
$(A,B)$. Its other points are $(A+n\sigma,B-n\rho)$ with $n\ge1$, and their
total degree is less than $A+B=hg$ because $\sigma<\rho$. So the power
$\ell_{\rho,\sigma}(P)^{v_{\rho,\sigma}(K_\xi)}$ has degree
$hg\,v_{\rho,\sigma}(K_\xi)$, whereas
$\ell_{\rho,\sigma}(K_\xi)^{g\omega}$ has degree at most $g\omega hk$. Hence
$v_{\rho,\sigma}(K_\xi)\le k\omega$, and equality holds. Then
$(\ell_{\rho,\sigma}(K_\xi)^g/\ell_{\rho,\sigma}(P)^k)^\omega$ is a nonzero
constant. A rational function with a constant power is constant, because
$\bar\Bbbk$ is algebraically closed in $\bar\Bbbk(x,y)$. Thus $\ell_{\rho,\sigma}(P)^k$ is a $g$-th power up to a scalar, and
\cref{lem:normal-form}(d) gives $L\mid k$. By \eqref{eq:degree-count}, this
bounds $\dim Z$ by the number of elements of the set in the statement.

\emph{Counting.} Put $k_0=\min(2g,\lfloor(\rho+\sigma)/\omega\rfloor)$. Since
$L\mid g$, the set in the statement consists of the $2g/L$ multiples of $L$ in
$[1,2g]$ and the integers $1\le k\le k_0$ not divisible by $L$. So it has
$2g/L+k_0-\lfloor k_0/L\rfloor$ elements. The identity
$b(\rho+\sigma)=(b-a)\rho+\omega$, the inequality $\rho\le bL$ of
\cref{lem:normal-form}(d) and $\omega\ge1$ give
\[
 \frac{\rho+\sigma}{\omega}=\frac{(b-a)\rho}{b\omega}+\frac1b\le(b-a)L+\frac1b .
\]
For $\sigma\le-1$, this is the bound of Makar-Limanov and Trakhtenberg on
$\tau=(\rho+\sigma)/\omega$ \cite[p.~11]{MLT}.
Since $b\ge2$, it follows that $k_0\le(b-a)L$. The function
$k\mapsto k-\lfloor k/L\rfloor$ is nondecreasing, and its value at $(b-a)L$ is
$(b-a)(L-1)$. This bounds the number of elements of that set by $2g/L+(b-a)(L-1)$.
\end{proof}
\section{Two reductions}\label{sec:reductions}
The count of \cref{prop:stratum} alone is too weak for two kinds of strata.

\subsection{Shears of the target}\label{subsec:target-shear}
If $j$ divides $g$, the parts of degree $d$ of the components of a map $F$ in
a stratum with data $h,a,b,g,j$ are multiples of the $(g/j)$-th power of the leading form of $Q$. A
shear of the target removes these parts and lowers the degree.

\begin{proposition}\label{prop:target-shear}
For $m\ge1$, put $N_m=\dim(J_m^0\setminus G_m^0)$, with
$\dim\varnothing=-\infty$ as in \cite[Section~1.1]{Dim}. Let $h\ge3$ and
$d>h$ be integers. Then the set of maps in $J_d^0\setminus G_d^0$ that lie in a
stratum of $J_d^0$ (\cref{sec:potentials}) with data $h,a,b,g,j$ for some
$a,b,g,j$ with $j\mid g$ has dimension at most
\[
 \max\bigl(N_{d-h}+1,\ N_{\lfloor d/2\rfloor}+2\bigr).
\]
\end{proposition}

\begin{proof}
We write $u,v$ for the coordinates of the target. For $t\in\mathbb C$ put
$\pi_t=v-tu$, and put $\pi_\infty=u$. For an integer $q\ge2$ and
$\lambda\in\mathbb C$, define
\[
 T_{t,\lambda}(u,v)=\bigl(u+\lambda\pi_t^q,\ v+t\lambda\pi_t^q\bigr)\quad(t\in\mathbb C),
 \qquad T_{\infty,\lambda}(u,v)=\bigl(u,\ v+\lambda u^q\bigr).
\]
Then $\pi_t\circ T_{t,\lambda}=\pi_t$. In the coordinates $(\pi_t,u)$ for
$t\in\mathbb C$, and $(u,v)$ for $t=\infty$, the map $T_{t,\lambda}$ fixes the
first coordinate and adds $\lambda$ times its $q$-th power to the second. So
$T_{t,\lambda}$ is a shear of the target, that is, an automorphism with Jacobian determinant one and inverse
$T_{t,-\lambda}$. It fixes the origin
and has derivative $I_2$ there, because $q\ge2$. Hence, for $\Gamma\in J_m^0$,
the map $T_{t,\lambda}\circ\Gamma$ is normalized and has Jacobian determinant
one, and it is invertible exactly when $\Gamma$ is.

\emph{Reduction.} Let $F$ be a map in the set of the statement, and put $q=g/j$, so that
$q\ge2$. By \cite[Lemma~2.1]{Dim}, there is a nonzero form $\Omega$ such that
the vector of the parts of degree $d$ of $F$ is $\Omega\cdot(1,t)$ with
$t\in\mathbb C$, or $\Omega\cdot(0,1)$, in which case we put $t=\infty$. So
$\pi_t\circ F$ is $F_2-tF_1$ or $F_1$. By the uniqueness of the constant
$\gamma_0$ in \cref{lem:normal-form}, the polynomial $\pi_t\circ F$ equals
$\pm Q$, written in the original coordinates. Hence $\deg(\pi_t\circ F)=e=hj$.
Let $X,Y$ be the linear factors of $\Omega$ of multiplicities $A,B$. Then
$\Omega\sim(X^aY^b)^g$ and
$(\pi_t\circ F)_e\sim(X^aY^b)^j$, so $\Omega=\lambda_0(\pi_t\circ F)_e^q$ for some
$\lambda_0\ne0$. Put $\Gamma=T_{t,-\lambda_0}\circ F$. Then $\Gamma$ is $F$
minus $\lambda_0(\pi_t\circ F)^q$ times $(1,t)$ or $(0,1)$. Its part of degree
$d$ vanishes, and $(\pi_t\circ F)^q$ has degree $d$. So $\deg\Gamma<d$. Since
$T_{t,\lambda_0}$ is an automorphism and $F$ is noninvertible, $\Gamma$ is
noninvertible, and $F=T_{t,\lambda_0}\circ\Gamma$. Moreover,
$\pi_t\circ\Gamma=\pi_t\circ F$ has degree $e$.

Put $d_1=\deg\Gamma$. The vector of the parts of degree $d_1$ of $\Gamma$ is
nonzero. So the linear forms $\pi$ on the target with $\deg(\pi\circ\Gamma)<d_1$
form, together with $0$, a subspace of dimension at most one. If
$\deg(\pi_t\circ\Gamma)=d_1$, then $d_1=hj\le hg/2=d/2$.

Suppose that $d_1$ is larger than $\deg(\pi_t\circ\Gamma)=e$. Choose a
linear form $\pi$ with $\pi(1,t)=1$, or $\pi(0,1)=1$ if $t=\infty$. This form $\pi$ is not
proportional to $\pi_t$, so $\deg(\pi\circ\Gamma)=d_1$. The bracket of
$\pi\circ\Gamma$ and $\pi_t\circ\Gamma$ is a nonzero constant, so its part of
degree $d_1+e-2>0$ vanishes. Then \eqref{eq:euler} for the weights $(1,1)$
gives $(\pi\circ\Gamma)_{d_1}^{\,e}\sim(X^aY^b)^{jd_1}$. By unique
factorization, the exponent of $X$ in $(\pi\circ\Gamma)_{d_1}$ is
$ajd_1/e=ad_1/h$. Since $\gcd(a,h)=1$, it follows that $h\mid d_1$, so
$d_1\le d-h$.
Moreover, $t$ is determined by $\Gamma$, as the unique element of
$\mathbb C\cup\lbrace\infty\rbrace$ with $\deg(\pi_t\circ\Gamma)<d_1$.

\emph{Counting.} For each $q$, and on each of the charts $t\in\mathbb C$ and
$t=\infty$, the map $(\Gamma,t,\lambda)\mapsto T_{t,\lambda}\circ\Gamma$ is
a morphism. Let $\mathcal P_1$ be the set of triples with
$\Gamma\in J_{d-h}^0\setminus G_{d-h}^0$ and
$\deg(\pi_t\circ\Gamma)<\deg\Gamma$. The set $\mathcal P_1$ is constructible, because the degree
conditions are tested on coefficients. Its fibers over $\Gamma$ have dimension
at most one, since $t$ is determined. So
$\dim\mathcal P_1\le N_{d-h}+1$. Let
$\mathcal P_2=(J_{\lfloor d/2\rfloor}^0\setminus G_{\lfloor d/2\rfloor}^0)
\times(\mathbb C\cup\lbrace\infty\rbrace)\times\mathbb C$, of dimension at most
$N_{\lfloor d/2\rfloor}+2$. By the preceding paragraphs, the set in \cref{prop:target-shear} lies in the union over
$2\le q\le d$ of the images of $\mathcal P_1\cup\mathcal P_2$. The image of a
constructible set under a morphism has dimension at most that of the set.
\end{proof}

\subsection{A second edge}\label{subsec:second-edge}
For $(a,b)=(1,2)$ and $L=2$, the polynomial $p_0$ has two distinct roots, and a
second edge of the Newton polygon at the root of larger multiplicity plays the
role of the first edge in \cref{prop:stratum}.

\begin{proposition}\label{prop:second-edge}
Let $d\ge2$, and let $Z$ be an irreducible locally closed subset of $J_d^0$
contained in a stratum with data $h=3$, $(a,b)=(1,2)$, $g$ and $j$. Suppose that the
integer $L$ of \cref{prop:stratum} for $Z$ equals $2$. Then there is an
integer $L_2\ge2$ with $L_2\mid g/2$, $L_2\mid j/2$ and $g\ge4L_2$ such that
\[
 \dim Z\le L_2+\frac g{L_2}\le\frac g2+2=\frac d6+2 .
\]
\end{proposition}

\begin{proof}
Let $F$ be the generic point of $Z$, and let $P,Q,p_0,q_0,\rho,\sigma$ be as in
\cref{lem:normal-form}, over an algebraic closure of $\mathbb C(Z)$. By
\cref{lem:strata}, $F$ has the data of the stratum. By
\cref{lem:normal-form}(d), $L\mid g$ and $L\mid j$, so $g$ and $j$ are even.

\emph{The first edge.} Suppose that $\sigma\le-1$. Since $a=1$ and $L=2$,
\cref{lem:edge-arithmetic} gives $-\sigma\le1$, so $\sigma=-1$. Then
\eqref{eq:edge-relations} reads $\tau=1+\mu$ and $2\tau=1+\rho\mu$. Hence
$(\rho-2)\mu=1$, so $\mu=1$ and $\tau=2$, contrary to $L\nmid\tau$. So
$(\rho,\sigma)=(1,0)$, $\omega=1$, and $p_0$ has at least two distinct roots.
Here, $\ell_{1,0}(P)=x^gp_0(y)$, and \cref{lem:edge-equation} applies with
$p=p_0$ and $\nu=1/g$. Since $\deg p_0=B=2g$, part~(b) gives $\deg U=2$, and
part~(a) shows that $p_0$ has exactly two distinct roots. By
\cref{lem:normal-form}(d), $\ell_{1,0}(P)\sim E^{g/2}$, where $E$ has top point
$(2,4)$ and weight $2$. So $E=x^2E(1,y)$, and the polynomial $E(1,y)$ has the two
roots of $p_0$. If both had multiplicity two, then $E(1,y)\sim f^2$ for a
polynomial $f$, and $\ell_{1,0}(P)\sim(xf)^g$ would give $L=1$. Hence there are
distinct $y_1,y_2$ with
\[
 p_0\sim(y-y_1)^{g/2}(y-y_2)^{3g/2},\qquad
 q_0\sim(y-y_1)^{j/2}(y-y_2)^{3j/2},
\]
where the second relation follows from $q_0^g\sim p_0^j$ by unique
factorization.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.35cm,y=0.35cm,>={Stealth[length=4pt]},font=\footnotesize,
  pt/.style={circle,fill,inner sep=0pt,minimum size=3pt}]
\fill[black!12] (0,0)--(2,0)--(8,12)--(8,16)--(0,16)--cycle;
\draw[densely dashed] (2,0)--(8,0)--(8,12);
\draw[->] (0,0)--(10.5,0) node[below] {$i_1$};
\draw[->] (0,0)--(0,17.3) node[left] {$i_2$};
\node[below] at (0,0) {$0$};
\node[below] at (2,0) {$2$};
\node[below] at (8,0) {$8$};
\node[left] at (0,16) {$16$};
\draw[dotted,thick] (0,0)--(8,12);
\draw[very thick] (2,0)--(8,12)--(8,16);
\foreach \k in {12,...,16} \node[pt] at (8,\k) {};
\foreach \k in {0,...,5} \node[pt] at (2+\k,2*\k) {};
\node[above] at (8,16) {$(g,2g)$};
\node[left=2pt] at (8,12.4) {$(g,3g/2)$};
\draw[->,thick] (8.25,14.5)--(10.6,14.5) node[above] {$(1,0)$};
\draw[->,thick] (3.72,2.89)--(5.56,1.97) node[below] {$(2,-1)$};
\end{tikzpicture}
\caption{The first and the second edge of $P$ (thick) in the coordinates of the
proof of \cref{prop:second-edge}, drawn to scale for the data of
\cref{fig:first-edge}(a). After the translation, $p_0\sim(y+4)^4y^{12}$. The
second edge is drawn for $(\rho_2,\sigma_2)=(2,-1)$, $L_2=2$ and
$\ell_{\rho_2,\sigma_2}(P)\sim x^2(xy^2-1)^6$. These values satisfy
$L_2\mid g/2$, $L_2\mid j/2$, $g\ge4L_2$, $\rho_2\le3L_2$ and
$-\sigma_2\le2L_2$. The support of $P$ lies in the shaded region, the part of
the rectangle $[0,g]\times[0,2g]$ where the weights for $(1,0)$ and
$(\rho_2,\sigma_2)$ are at most those of $(g,3g/2)$. The dots are the points of
the support on the two edges, and the arrows are the two weight vectors. The
points of the dotted segment from the origin to $(g,3g/2)$ have ratio $2/3$.}
\label{fig:second-edge}
\end{figure}

\emph{Coordinates.} Choose the coordinates of \cref{lem:normal-form}(a) and~(b)
over the field generated over $\mathbb C(Z)$ by the coefficients of the two
linear factors of a leading form of $F$ (\cref{lem:normal-form}(e)). Then
$y_1$ and $y_2$ are algebraic over this field. Let $\Bbbk$ be a finite
extension of it that contains $y_1$ and $y_2$. Replace the translation of \cref{lem:normal-form}(b) by the
translation in $y$ that moves $y_2$ to $0$, and put $y_0=y_1-y_2\ne0$, the new
root of multiplicity $g/2$. The conclusions of \cref{lem:normal-form}(a), (c)
and~(d) remain true for the weight $(1,0)$, with the same $L$, because a
translation in $y$ only translates $p_0$ in $\ell_{1,0}(P)=x^gp_0(y)$. So the
proof of \cref{prop:stratum} applies with this field and these coordinates. Now
$p_0\sim(y-y_0)^{g/2}y^{3g/2}$ and $q_0\sim(y-y_0)^{j/2}y^{3j/2}$.

\emph{Potentials and the first edge.} Let $\xi$ be a derivation with
$\deg H_\xi=3k$, and put $K=K_\xi$. Suppose that $k\ge2$, so that
$k\omega>\rho+\sigma=1$. By \eqref{eq:first-edge-power},
$\deg_xK=v_{1,0}(K)=k$ and $\ell_{1,0}(K)^g\sim\ell_{1,0}(P)^k$. Write
$\ell_{1,0}(K)=x^k\kappa(y)$. Then
$\kappa^g\sim p_0^k\sim((y-y_0)y^3)^{gk/2}$. By unique factorization, $k$ is
even and $\kappa\sim(y-y_0)^{k/2}y^{3k/2}$. Since $y_0\ne0$, the point
$(k,3k/2)$ lies in the support of $K$.

\emph{The second edge.} The point $(g,3g/2)$ lies in the support of $P$, and
$(j,3j/2)$ in that of $Q$. Consider the ratios $(g-i_1)/(3g/2-i_2)$ over the
points $(i_1,i_2)$ of the support of $P$ with $i_1<g$ and $i_2<3g/2$, and the
ratios $(j-i_1)/(3j/2-i_2)$ over the points of the support of $Q$ with
$i_1<j$ and $i_2<3j/2$. As in the proof of \cref{lem:normal-form}(c), a point
$(i_1,0)$ with $i_1\ge1$ lies in the support of $P$ or of $Q$. Since $y$
divides $p_0$ and $q_0$, this point has $i_1<g$ in the first case and $i_1<j$
in the second. Its ratio is less than $2/3$. So these ratios form a nonempty
finite set of positive numbers whose least element is less than $2/3$. Write this
least element as $-\sigma_2/\rho_2$ with coprime $\rho_2>0>\sigma_2$. Put
$\omega_2=2\rho_2+3\sigma_2$. Then $\rho_2+\sigma_2>0$ and $\omega_2>0$.
\Cref{fig:second-edge} shows the two edges of the Newton polygon of $P$ at
$(g,3g/2)$.

For the weight $(\rho_2,\sigma_2)$, the points of the support of $P$ with
$i_1=g$, other than $(g,3g/2)$, have $i_2>3g/2$ and hence smaller weight. A
point with $i_1<g$ has weight at least that of $(g,3g/2)$ exactly when
$i_2<3g/2$ and $(g-i_1)/(3g/2-i_2)\le-\sigma_2/\rho_2$. The same holds for $Q$
and $(j,3j/2)$. Hence $v_{\rho_2,\sigma_2}(P)=(g/2)\omega_2$ and
$v_{\rho_2,\sigma_2}(Q)=(j/2)\omega_2$, and one of the two weighted leading
forms has a second term. Every term $x^{i_1}y^{i_2}$ of either form has
$\rho_2i_1>0$, because its weight is positive and $\sigma_2<0$. So $x$ divides
both forms and their bracket. If the bracket were nonzero, it would be the part
of $[P,Q]=1$ of weight
$v_{\rho_2,\sigma_2}(P)+v_{\rho_2,\sigma_2}(Q)-(\rho_2+\sigma_2)$, so it would
equal $1$, which $x$ does not divide. So the bracket vanishes, and
\eqref{eq:euler} gives
$\ell_{\rho_2,\sigma_2}(P)^{j/2}\sim\ell_{\rho_2,\sigma_2}(Q)^{g/2}$, because
a rational function with a constant power is constant. By unique
factorization, neither form is a monomial. The points of the support of
$\ell_{\rho_2,\sigma_2}(P)$ are $(g+n\sigma_2,3g/2-n\rho_2)$ with $n\ge0$,
because $\deg_xP=g$. So $(g,3g/2)$ is its top point.

\emph{The index of the second edge.} Let $L_2$ be the least positive integer
$i$ for which $\ell_{\rho_2,\sigma_2}(P)^i$ is a $(g/2)$-th power up to a
scalar. The proof of \cref{lem:normal-form}(d) applies with $g/2$, $j/2$,
$(2,3)$, $(\rho_2,\sigma_2)$, $L_2$ and $E_2$ in place of $g$, $j$, $(a,b)$,
$(\rho,\sigma)$, $L$ and $E$. It gives the conclusions of
\cref{lem:normal-form}(d) with these replacements. In particular,
$\rho_2\le3L_2$ and $-\sigma_2\le2L_2$.

Suppose that $L_2=1$. Then $\rho_2\le3$, $-\sigma_2\le2$ and
$-\sigma_2/\rho_2<2/3$, so $(\rho_2,\sigma_2)$ is $(2,-1)$ or $(3,-1)$. We
apply \cref{lem:edge-equation} to $P$ and the weight $(\rho_2,\sigma_2)$, with
$p\sim E_2(1,z)^{g/2}$ and a nonzero $c_2\in\Bbbk$.
\begin{itemize}
\item If $(\rho_2,\sigma_2)=(2,-1)$, then $E_2\sim x^2y^3+c_2xy$,
 $\omega_2=1$ and $\nu=2/g$. The root $0$ of $p\sim(z^3+c_2z)^{g/2}$ has
 multiplicity $g/2$, and $\nu g/2=1$, contrary to
 \cref{lem:edge-equation}(a).
\item If $(\rho_2,\sigma_2)=(3,-1)$, then $E_2\sim x^2y^3+c_2x$,
 $\omega_2=3$ and $\nu=4/(3g)$. The polynomial $p\sim(z^3+c_2)^{g/2}$ has
 three distinct roots and degree $3g/2$. So \cref{lem:edge-equation}(b) gives
 $\deg U=2$, whereas \cref{lem:edge-equation}(a) requires $\deg U\ge3$.
\end{itemize}
So $L_2\ge2$. Since $L_2$ divides $j/2$ and $g/2$ and $j<g$, we get
$g/(2L_2)\ge2$. Hence $g\ge4L_2$.

\emph{The divisibility.} Suppose now that $k\ge2$, so that $k$ is even, and
that $(k/2)\omega_2>\rho_2+\sigma_2$. The point $(k,3k/2)$ of the support of $K$
has weight $(k/2)\omega_2$, so
$v_{\rho_2,\sigma_2}(K)\ge(k/2)\omega_2>\rho_2+\sigma_2$. If
$[\ell_{\rho_2,\sigma_2}(P),\ell_{\rho_2,\sigma_2}(K)]$ were nonzero, it would
be the part of $[P,K]$ of weight
$v_{\rho_2,\sigma_2}(P)+v_{\rho_2,\sigma_2}(K)-(\rho_2+\sigma_2)$. This is
impossible, because $[P,K]=\xi P$ by \eqref{eq:potential-bracket}, the weight
exceeds $v_{\rho_2,\sigma_2}(P)$, and the support of $\xi P$ lies in that of
$P$. So the bracket vanishes, and \eqref{eq:euler}
gives
$\ell_{\rho_2,\sigma_2}(K)^{(g/2)\omega_2}\sim
\ell_{\rho_2,\sigma_2}(P)^{v_{\rho_2,\sigma_2}(K)}$. The points of the support
of $\ell_{\rho_2,\sigma_2}(P)$ other than $(g,3g/2)$ have exponent of $x$ less
than $g$, because $\sigma_2<0$. So the largest exponent of $x$ in
$\ell_{\rho_2,\sigma_2}(P)^{v_{\rho_2,\sigma_2}(K)}$ is
$g\,v_{\rho_2,\sigma_2}(K)$. In
$\ell_{\rho_2,\sigma_2}(K)^{(g/2)\omega_2}$, it is at most $(g/2)\omega_2k$,
because $\deg_xK=k$. Hence $v_{\rho_2,\sigma_2}(K)=(k/2)\omega_2$. Hence
$(\ell_{\rho_2,\sigma_2}(K)^{g/2}/\ell_{\rho_2,\sigma_2}(P)^{k/2})^{\omega_2}$
is constant, and so is
$\ell_{\rho_2,\sigma_2}(K)^{g/2}/\ell_{\rho_2,\sigma_2}(P)^{k/2}$, because
an algebraic closure of $\Bbbk$ is algebraically closed in its field of
rational functions. Thus
$\ell_{\rho_2,\sigma_2}(K)^{g/2}\sim\ell_{\rho_2,\sigma_2}(P)^{k/2}$, so
$L_2\mid k/2$, that is, $2L_2\mid k$.

\emph{Counting.} The identity $3(\rho_2+\sigma_2)=\omega_2+\rho_2$ and the
bounds $\rho_2\le3L_2$ and $\omega_2\ge1$ give
\[
 \frac{2(\rho_2+\sigma_2)}{\omega_2}=\frac23+\frac{2\rho_2}{3\omega_2}\le2L_2+\frac23 .
\]
So the degrees $3k$ of nonzero elements of $\mathcal H$ have $k=1$, or $k$ even
with $k<2L_2$, or $2L_2\mid k\le2g$. There are $1+(L_2-1)+g/L_2$ values
of $k$ of these kinds, because $L_2\mid g/2$. By \eqref{eq:degree-count},
$\dim Z\le L_2+g/L_2$. The function $c\mapsto c+g/c$ is convex for $c>0$, so
its maximum on the interval $[2,g/4]$, which contains $L_2$, is attained at an
endpoint. The values there are $2+g/2$ and $g/4+4$, and $g/4+4\le g/2+2$
because $g\ge8$. This gives the second inequality, and $g/2+2=d/6+2$ because
$d=3g$.
\end{proof}
\section{Proof of the upper bound}\label{sec:upper}
We prove the upper bound of \cref{thm:bounds} by induction on the degree, as
in the proof of \cite[Theorem~1.1]{Dim}.

\begin{proof}[Proof of the upper bound in \cref{thm:bounds}]
With $N_m$ as in \cref{prop:target-shear}, we show that
\begin{equation}\label{eq:normalized-upper}
 N_m\le\lfloor m/4\rfloor+2\qquad\text{for every integer }m\ge1 .
\end{equation}
For $m=1$, the set $J_1^0$ consists of the identity
\cite[Section~4.3]{Dim}, so $N_1=-\infty$. Let
$d\ge2$, and assume \eqref{eq:normalized-upper} for $m<d$. The maps in
$J_d^0\setminus G_d^0$ of degree less than $d$ lie in
$J_{d-1}^0\setminus G_{d-1}^0$, of dimension at most $\lfloor(d-1)/4\rfloor+2$.

\emph{Two directions.} The maps of degree $d$ with two directions lie in the
finitely many strata of $J_d^0$, which are constructible by \cref{lem:strata}.
A nonempty stratum with data $h,a,b,g,j$ has $d=hg$ and, by \cref{lem:index}, $g\ge4$
and $d\ge12$. For the strata with $h\ge4$ and $j\mid g$,
\cref{prop:target-shear} and \eqref{eq:normalized-upper} for $d-h$ and
$\lfloor d/2\rfloor$ bound the dimension of the noninvertible maps by
\[
 \max\bigl(\lfloor(d-h)/4\rfloor+3,\ \lfloor d/8\rfloor+4\bigr)\le\lfloor d/4\rfloor+2 .
\]
We have $\lfloor(d-h)/4\rfloor+3\le\lfloor d/4\rfloor+2$ because $h\ge4$, and
$\lfloor d/8\rfloor+4\le\lfloor d/4\rfloor+2$ because
$\lfloor d/4\rfloor-\lfloor d/8\rfloor\ge2$ for $d\ge12$.

Decompose the noninvertible maps of the other strata into finitely many
irreducible locally closed subsets $Z$. By \cref{lem:strata}, the generic point
of $Z$ has the data $h,a,b,g,j$ of the stratum of $Z$, and \cref{lem:index}
for it gives $L\ge2$ and $g/L\ge2$. If $h\ge4$, then $j\nmid g$. Since $L\mid j$
and $j<g$, the case $g/L=2$ would give $j=L$, which divides $g$. So $g/L\ge3$
when $h\ge4$. We use \cref{prop:stratum}, where $b-a\le h-2$ because $a\ge1$
and $a+b=h$.
\begin{itemize}
\item If $h\ge8$, then the set in \cref{prop:stratum} lies in $[1,2g]$, so
 $\dim Z\le2g=2d/h\le d/4$.
\item If $4\le h\le7$, then $\dim Z\le2g/L+(h-2)(L-1)$. The difference
 $2g/L+(h-2)(L-1)-hg/4$ is nonincreasing in $g/L$, because $h\ge4$ and $L\ge2$ give $hL\ge8$. At
 $g/L=3$ it equals $8-h+L(h/4-2)$, which is nonincreasing in $L$ because
 $h<8$. So the difference is at most its value $4-h/2\le2$ at $g/L=3$ and
 $L=2$.
\item If $h=3$ and $L\ge3$, then $\dim Z\le2g/L+L-1$, because $b-a=1$ for $h=3$. The difference
 $2g/L+L-1-3g/4$ is decreasing in $g/L$, because $L\ge3$, and its value at $g/L=2$ is
 $3-L/2\le3/2$.
\item If $h=3$ and $L=2$, then $\dim Z\le d/6+2$ by \cref{prop:second-edge}.
\end{itemize}
In every case, $\dim Z\le d/4+2$, and so $\dim Z\le\lfloor d/4\rfloor+2$.

\emph{One direction.} By \cite[(4.1)]{Dim}, a map $F$ of degree $d$ with one
direction is $F'\circ S$ for a map $F'\in J_r^0$ of degree $r<d$ and a shear
$S$ that adds to $Y$ a polynomial in $X$ of degree $s\ge2$. Since $S$ is an
automorphism, $F'$ is noninvertible if $F$ is. So the noninvertible maps $F$
form the image of finitely many parameter sets of triples $(F',t,S)$ with $F'$
noninvertible \cite[Section~4.3]{Dim} under the map
$(F',t,S)\mapsto F'\circ S$, where $t$ determines $X$ and $Y$. The image of a
parameter set has dimension at most that of the set. By the fiber dimension
theorem, the dimension of the set is at most that of the set of maps $F'$ plus
the largest dimension of a fiber of the projection $(F',t,S)\mapsto F'$, as in
\cite[Section~4.3]{Dim}. Repeated degree reduction of $F'$, changing the
direction when necessary, preserves noninvertibility and lowers the degree
\cite[Section~4.3]{Dim}. It cannot reach degree one, since a map in $J_1^0$ is
the identity. So it ends at a noninvertible map with two directions, whose
degree is at most $r$ and at least $12$ by \cref{lem:index}. Hence $r\ge12$. By
\eqref{eq:normalized-upper} for $r$, the maps $F'$ form a set of dimension at
most $\lfloor r/4\rfloor+2$. Since
$\lfloor r/4\rfloor+2+(d-r)/4\le d/4+2$, it suffices to bound the dimension of
the fibers of the projection $(F',t,S)\mapsto F'$ by $(d-r)/4$. We use the two cases
of \cite[Lemma~4.1]{Dim}.
\begin{itemize}
\item In case~(a), some leading form of $F'$ is not divisible by $X$. The
 fibers have dimension at most $s$, and $d=rs$. So
 $(d-r)/4=r(s-1)/4\ge3(s-1)\ge s$, because $s\ge2$.
\item In case~(b), every leading form of $F'$ is divisible by $X$. The fibers
 have dimension at most $s-1$. The proof of \cite[Lemma~4.1(b)]{Dim} shows
 that $d-r$ is at least $s-1$ times the multiplicity of a linear factor of a
 leading form of $F'$, where this leading form has a second linear factor.
Such a factor exists, because the shears with direction $X$ are combined in
$S$, so no leading form of $F'$ is proportional to $X^r$
\cite[Section~4.1]{Dim}.
 By \cref{lem:normal-form}(a) and \cref{lem:index} for $F'$, this
 multiplicity is a multiple of the integer $g$ of $F'$, and $g\ge4$. So
 $(d-r)/4\ge s-1$.
\end{itemize}
Hence the noninvertible maps of degree $d$ with one direction also form a set
of dimension at most $\lfloor d/4\rfloor+2$. This proves
\eqref{eq:normalized-upper}.

The isomorphism \cite[(2.1)]{Dim}, which composes a map with automorphisms of
the target, carries
$\mathbb C^2\times\mathrm{SL}_2(\mathbb C)\times(J_d^0\setminus G_d^0)$ onto
$J_d\setminus G_d$. The factor $\mathbb C^2\times\mathrm{SL}_2(\mathbb C)$ has
dimension $5$, so $\dim(J_d\setminus G_d)\le\lfloor d/4\rfloor+7$. Let $C$ be an irreducible
component of $J_d$ not contained in $G_d$. Since $G_d$ is closed in $J_d$
\cite[Section~2.1]{Dim}, the set $C\setminus G_d$ is a nonempty open subset of
$C$. Hence $\dim C=\dim(C\setminus G_d)\le\lfloor d/4\rfloor+7$.
\end{proof}
\section{Affine symmetries and the lower bound}\label{sec:symmetry}
We prove \cref{thm:symmetry} and deduce the lower bound of \cref{thm:bounds}.

\subsection{Keller maps and affine vector fields}\label{subsec:affine-symmetry}
The proof splits $V$ into its semisimple and nilpotent parts and treats the two
cases separately.

\begin{proof}[Proof of \cref{thm:symmetry}]
We write $x,y$ for the coordinates of the source and $u,v$ for those of the
target, and identify a vector field with the derivation of the polynomial ring
that it defines. Let
$F^\ast\colon\mathbb C[u,v]\to\mathbb C[x,y]$ be the pullback
$\varphi\mapsto\varphi\circ F$. It is injective because $F$ is dominant, its
Jacobian determinant being a nonzero constant. For $\varphi\in\mathbb C[u,v]$, the
chain rule and $DF\cdot V=W\circ F$ give $V(\varphi\circ F)=(W\varphi)\circ F$,
that is, $V\circ F^\ast=F^\ast\circ W$. Hence the subalgebra
$\mathcal R=F^\ast\mathbb C[u,v]$ of $\mathbb C[x,y]$ is stable under $V$.

\emph{Jordan decomposition.} The derivation $V$ preserves the space of affine
functions, spanned by $1,x,y$, and vanishes on $1$. The vector $1$ lies in the generalized
eigenspace of the eigenvalue $0$, on which the semisimple part of the action
of $V$ on this space vanishes and the nilpotent part agrees with $V$. So both
parts also kill $1$. Since a
derivation is determined by its values on $x$ and $y$, the two parts are the
actions of affine vector fields $V_s$ and $V_n$. Then $V=V_s+V_n$, and
$[V_s,V_n]=0$ because the derivation $[V_s,V_n]$ vanishes on $x$ and $y$. The field $V_n$ is
nilpotent on $x$ and $y$, hence locally nilpotent by the Leibniz rule. The space of
affine functions has a basis of eigenvectors of $V_s$ containing $1$. After an
affine change of coordinates on the source, which preserves the hypotheses of \cref{thm:symmetry}, the
other two members are $x$ and $y$. So $V_sx=\kappa_1x$ and $V_sy=\kappa_2y$ for
some $\kappa_1,\kappa_2\in\mathbb C$. By the Leibniz rule, each monomial
$x^{i_1}y^{i_2}$ is an eigenvector of $V_s$ with eigenvalue
$i_1\kappa_1+i_2\kappa_2$.

Let $N\ge0$ be an integer. The polynomials of degree at most $N$ form a
finite-dimensional space, spanned by the monomials $x^{i_1}y^{i_2}$ with
$i_1+i_2\le N$ and preserved by $V_s$ and $V_n$. On this space, $V_s$ is
diagonalizable, $V_n$ is nilpotent, and the two commute. So $V=V_s+V_n$ is the
Jordan decomposition on this space, and $V_s$ and $V_n$ act on it as polynomials in $V$.
The intersection of $\mathcal R$ with this space is stable under $V$, since $V$
does not raise degrees. Hence it is stable under $V_s$ and $V_n$. As $N$ is
arbitrary, $\mathcal R$ is stable under $V_s$ and $V_n$. Therefore
$W_n=(F^\ast)^{-1}\circ V_n\circ F^\ast$ is a derivation of $\mathbb C[u,v]$, and
$V_n\circ F^\ast=F^\ast\circ W_n$.

\emph{Case $V_n\ne0$.} Then $W_n\ne0$. Indeed,
$DF\cdot V_n=(F^\ast(W_nu),F^\ast(W_nv))$, so $W_n=0$ would give $V_n=0$,
because $DF$ is invertible. The
derivation $W_n$ is locally nilpotent. Indeed, let
$\varphi\in\mathbb C[u,v]$. Some power of $V_n$ annihilates $F^\ast\varphi$, and the
same power of $W_n$ annihilates $\varphi$ because $F^\ast$ is injective. By Rentschler's
theorem \cite{Rentschler}, the kernel of a nonzero locally nilpotent derivation of $\mathbb C[u,v]$
is generated by a variable, that is, by a component of an automorphism of the
plane. The same holds for $\mathbb C[x,y]$. Miyanishi gives this theorem with a
proof \cite[Corollary~1.2.6]{Miyanishi}.
So $\ker W_n=\mathbb C[\psi]$ and $\ker V_n=\mathbb C[\vartheta]$ for variables
$\psi$ of $\mathbb C[u,v]$ and $\vartheta$ of $\mathbb C[x,y]$.

Now $V_n(F^\ast\psi)=F^\ast(W_n\psi)=0$, so $F^\ast\psi=f(\vartheta)$ for a
polynomial $f\in\mathbb C[z]$. Choose $\vartheta_2$ and $\psi_2$ such that
$(\vartheta,\vartheta_2)$ and $(\psi,\psi_2)$ are coordinates on the source and
the target. In these coordinates, the first component of $F$ is $f(\vartheta)$, and
the Jacobian determinant of $F$ is a nonzero constant. This determinant equals
$\frac{df}{dz}(\vartheta)$ times the partial derivative of $F^\ast\psi_2$ with
respect to $\vartheta_2$. So both factors are nonzero constants, because the
units of $\mathbb C[\vartheta,\vartheta_2]$ are the nonzero constants. Hence
$f$ has degree one, and $F^\ast\psi_2$ is a nonzero multiple of $\vartheta_2$
plus a polynomial in $\vartheta$. Thus $F$ is triangular in these coordinates,
and it is an automorphism.

\emph{Case $V_n=0$.} Then $V=V_s\ne0$, so $(\kappa_1,\kappa_2)\ne(0,0)$. The
subgroup $\Lambda=\mathbb Z\kappa_1+\mathbb Z\kappa_2$ of $\mathbb C$ is free
abelian of rank one or two. So there is a homomorphism $\varpi\colon\Lambda\to\mathbb Z$
with $(\varpi(\kappa_1),\varpi(\kappa_2))\ne(0,0)$. Grade $\mathbb C[x,y]$ by giving
$x^{i_1}y^{i_2}$ the degree
$i_1\varpi(\kappa_1)+i_2\varpi(\kappa_2)=\varpi(i_1\kappa_1+i_2\kappa_2)$. Each
eigenspace of $V$ is spanned by the monomials with one value of
$i_1\kappa_1+i_2\kappa_2$, so it is homogeneous for this grading. On each space
of polynomials of degree at most $N$, the operator $V$ is diagonalizable and
preserves the intersection with $\mathcal R$. So $\mathcal R$ is the sum of its
intersections with the eigenspaces of $V$, and it is a graded subalgebra.

The grading is the algebraic action $\theta$ of $\mathbb G_m$ on the source given by
\[
 \theta_t(x,y)=(t^{\varpi(\kappa_1)}x,t^{\varpi(\kappa_2)}y),
\]
and $\theta$ is nontrivial. The isomorphism $F^\ast$ from $\mathbb C[u,v]$ onto the graded algebra
$\mathcal R$ transports the grading to $\mathbb C[u,v]$. This defines an algebraic
action $\eta$ of $\mathbb G_m$ on the target with
$\eta_t^\ast=(F^\ast)^{-1}\circ\theta_t^\ast\circ F^\ast$, that is,
$F\circ\theta_t=\eta_t\circ F$ for all $t\in\mathbb G_m$. So $F$ is an
automorphism by \cite[Theorem~3.4]{Shaska}.
\end{proof}

\subsection{Finite stabilizers and the lower bound}\label{subsec:lower-bound}
The affine group acts on $J_d^0\setminus G_d^0$ by changes of coordinates on the
source, and \cref{thm:symmetry} makes the stabilizers of noninvertible maps
finite.

Recall that $\mathrm{Aff}_2$ is a connected algebraic group of dimension $6$. For a polynomial map $F$ of
$\mathbb C^2$ with $\det DF(0)\ne0$, put $\mathrm{norm}(F)=DF(0)^{-1}(F-F(0))$.
It vanishes at the origin and has derivative $I_2$ there. For
$\alpha\in\mathrm{Aff}_2$ and $F\in J_d^0$, put
\begin{equation}\label{eq:affine-action}
 \alpha\cdot F=\mathrm{norm}(F\circ\alpha^{-1}).
\end{equation}
The Jacobian determinant of $F\circ\alpha^{-1}$ is the constant
$\det D\alpha^{-1}\ne0$, so $\alpha\cdot F$ has Jacobian determinant one. It has
the degree of $F$, so $\alpha\cdot F\in J_d^0$. Since
$\mathrm{norm}(\beta\circ F)=\mathrm{norm}(F)$ for every $\beta\in\mathrm{Aff}_2$,
the formula \eqref{eq:affine-action} defines an action of $\mathrm{Aff}_2$ on
$J_d^0$. The action is algebraic. Indeed, $\alpha\cdot F$ is
$F\circ\alpha^{-1}-F(\alpha^{-1}(0))$ multiplied by the inverse of the matrix
$DF(\alpha^{-1}(0))\thinspace D\alpha^{-1}$, whose determinant is
$\det D\alpha^{-1}$ because $\det DF=1$. The maps $\alpha\cdot F$ and $F$ differ by
affine automorphisms of the source and the target. So the action preserves
$J_d^0\setminus G_d^0$.

\begin{corollary}\label{cor:stabilizer}
Let $F\in J_d^0\setminus G_d^0$. Then the orbit map
$\mathrm{Aff}_2\to J_d^0$, $\alpha\mapsto\alpha\cdot F$, of the action
\eqref{eq:affine-action} has an injective differential at the identity. The
stabilizer of $F$ in $\mathrm{Aff}_2$ is finite, and the orbit
$\mathrm{Aff}_2\cdot F$ has dimension $6$.
\end{corollary}

\begin{proof}
We compute the differential of the orbit map at the identity over the dual
numbers. A tangent vector of $\mathrm{Aff}_2$ at the identity is an affine vector
field $V$ on the source. Put $\alpha=\mathrm{id}+\epsilon V$ with $\epsilon^2=0$, so
that $\alpha^{-1}=\mathrm{id}-\epsilon V$ and
$F\circ\alpha^{-1}=F-\epsilon\thinspace DF\cdot V$. Let $W$ be the affine vector
field on the target formed by the terms of degree at most one of the polynomial
map $DF\cdot V$. Since $F(0)=0$ and $DF(0)=I_2$, the map $F\circ\alpha^{-1}$ has
the value $-\epsilon W(0)$ and the derivative $I_2-\epsilon\thinspace DW$ at the
origin. Hence
\[
 \alpha\cdot F
 =(I_2+\epsilon\thinspace DW)\bigl(F-\epsilon\thinspace DF\cdot V+\epsilon W(0)\bigr)
 =F+\epsilon\bigl(W\circ F-DF\cdot V\bigr).
\]
So $V$ lies in the kernel of the differential exactly when $DF\cdot V=W\circ F$.
Since $F$ is not an automorphism, \cref{thm:symmetry} gives $V=0$, and the
differential is injective.

The orbit map is constant on the stabilizer of $F$, a closed subgroup of
$\mathrm{Aff}_2$. So the Lie algebra of the stabilizer lies in the kernel of the
differential and is zero. Hence the stabilizer has dimension zero and is
finite, and the orbit $\mathrm{Aff}_2\cdot F$ has dimension
$\dim\mathrm{Aff}_2=6$.
\end{proof}

\begin{proof}[Proof of the lower bound in \cref{thm:bounds}]
The set $G_d$ is closed in $J_d$ \cite[Section~2.1]{Dim}.
So $J_d^0\setminus G_d^0$ is open in $J_d^0$, and this
set is stable under $\mathrm{Aff}_2$. Let $C^0$ be an irreducible component of
$J_d^0\setminus G_d^0$. Each element of $\mathrm{Aff}_2$ permutes the finitely
many irreducible components of $J_d^0\setminus G_d^0$, and the connected group
$\mathrm{Aff}_2$ therefore maps $C^0$ to itself. So $C^0$ contains the orbit of
each of its points, and $\dim C^0\ge6$ by \cref{cor:stabilizer}.

The isomorphism \cite[(2.1)]{Dim} maps
$\mathbb C^2\times\mathrm{SL}_2(\mathbb C)\times(J_d^0\setminus G_d^0)$ onto
$J_d\setminus G_d$, as \cite[Section~2.1]{Dim} shows. The variety
$\mathbb C^2\times\mathrm{SL}_2(\mathbb C)$ is
irreducible of dimension $5$. Hence every irreducible component of
$J_d\setminus G_d$ is the image of
$\mathbb C^2\times\mathrm{SL}_2(\mathbb C)\times C^0$ for a component $C^0$ as
above, and it has dimension at least $11$.

Let $C$ be an irreducible component of $J_d$ not contained in $G_d$. As in the
proof of the upper bound, $C\setminus G_d$ is nonempty and open in $C$, so
$\dim(C\setminus G_d)=\dim C$. It is an irreducible component of $J_d\setminus G_d$. Indeed, the closure in $J_d$ of an irreducible
subset of $J_d\setminus G_d$ containing it is irreducible and contains $C$, so it
equals $C$. Hence $\dim C\ge11$.
\end{proof}
\section{Questions}\label{sec:questions}
The upper bound of \cref{thm:bounds} is linear in $d$. A bound of order $o(d)$
would prove the plane Jacobian conjecture.

\begin{proposition}\label{prop:linear}
The plane Jacobian conjecture holds if and only if there is a function
$\varphi$ with $\varphi(d)/d\to0$ as $d\to\infty$ such that
$\dim C\le\varphi(d)$ for every $d\ge2$ and every noninvertible component $C$
of $J_d$.
\end{proposition}

\begin{proof}
If the conjecture holds, then $J_d=G_d$ has no noninvertible components, and
we take $\varphi=0$. Conversely, suppose that such a function $\varphi$ exists
and that $F$ is a noninvertible Keller map of degree $m$. After composing
$F$ with a linear map of the target, we may assume that $F=(P,Q)$ has Jacobian
determinant one. Let $d\ge m$ and $r=\lfloor d/m\rfloor$. The maps
$(P,Q+f(P))$ with $f\in\mathbb C[z]$ of degree at most $r$ are obtained from
$F$ by shears of the target, so they lie in $J_d\setminus G_d$. They form an
affine space of dimension $r+1$, because $1,P,\dots,P^r$ are linearly
independent. This affine space is irreducible, so it lies in an irreducible
component $C$ of $J_d$, and $C$ is noninvertible. Hence
$\varphi(d)\ge\dim C\ge r+1>d/m$ for every $d\ge m$, which contradicts
$\varphi(d)/d\to0$.
\end{proof}

The proof of the upper bound in \cref{thm:bounds} excludes degrees $hk$ of
Hamiltonian potentials by conditions on edges of Newton polygons, with the
notation of \cref{prop:stratum,lem:normal-form}. These conditions are the
divisibilities $L\mid k$ and $2L_2\mid k$ of
\cref{prop:stratum,prop:second-edge}. Since $L$ and $2L_2$ divide $g$ and $j$,
they never exclude a $k$ divisible by $\gcd(g,j)$.

\begin{question}
Can conditions on edges of Newton polygons alone exclude the degrees $hk$ of
Hamiltonian potentials with $\gcd(g,j)\mid k$?
\end{question}

\begin{question}
Let $d\ge2$, and let $C$ be a noninvertible component of $J_d$. Suppose
that the general member $F$ of $C$ has degree $d$ and two directions, and that
the degree $e$
of \cref{lem:normal-form} for $F$ satisfies $2d=3e$. Is $C$ the closure of a single
orbit of the group of pairs $(\alpha,\beta)$ of invertible affine maps of
$\mathbb C^2$ with $\det D\alpha=\det D\beta$, acting by
$\Gamma\mapsto\beta\circ\Gamma\circ\alpha^{-1}$?
\end{question}
By \cref{cor:stabilizer} and \cite[(2.1)]{Dim}, the orbits of this group in
$J_d\setminus G_d$ have dimension $11$, so a positive answer gives
$\dim C=11$. For $2d=3e$, that is $2g=3j$, exactly six integers $k$ in
$[1,2g]$ are divisible by $\gcd(g,j)$. This number equals the dimension $6$ of
an orbit of $\mathrm{Aff}_2$ in $J_d^0\setminus G_d^0$ (\cref{cor:stabilizer}).

\end{document}